\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=1.03in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage{tikz,xcolor}
\usepackage[hidelinks,bookmarksnumbered=true,pdfencoding=auto]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={The Erdős–Hajnal property for nets with one lengthened arm},pdfauthor={Ruilin Shi},pdfsubject={Induced subgraphs and homogeneous sets}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{plain}

\newcommand{\eps}{\varepsilon}
\newcommand{\F}{\mathcal F}

\numberwithin{equation}{section}
\title{The Erd\H{o}s--Hajnal property for nets\\with one lengthened arm}
\author{Ruilin Shi\thanks{Department of Mathematics, Duke University, Durham,
NC 27710, USA. \href{mailto:ruilin.shi@duke.edu}{\texttt{ruilin.shi@duke.edu}}}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let $N_{1,1,k}$ be obtained from a triangle by attaching pendant paths
of lengths $1,1,k$ at its three distinct vertices. We prove that for
each fixed integer $k\ge 1$ there is a constant $c_k>0$ such that every
$n$-vertex graph with no induced $N_{1,1,k}$ contains a clique or an
independent set of size at least $n^{c_k}$. The case $k=1$ is the net.
In such a graph consider two disjoint sets $R,P$ and an induced
path of length $k$ outside them. If one endpoint is complete to $P$
and there are no other edges from the path to $R\cup P$, we bound
the number of distinct neighborhoods of vertices of $R$ in $P$ by
a polynomial in $|P|$ and the largest size of a clique or independent
set in $R$. This polynomial is independent of $k$. We obtain the
required path by passing to nested combs.
\end{abstract}

\section{Introduction}
For a graph $G$ let $h(G)=\max\{\alpha(G),\omega(G)\}$, the largest
size of a clique or an independent set in $G$. We call either type of
set \emph{homogeneous} and $h(G)$ the homogeneous number of $G$. A graph is $H$-free if it contains no induced
copy of $H$. Erd\H{o}s and Hajnal~\cite{eh} conjectured that for each
fixed $H$ there is a constant $c>0$ such that every nonempty $H$-free
graph $G$ satisfies $h(G)\ge |V(G)|^c$. We say that such an $H$ has the
\emph{Erd\H{o}s--Hajnal property}.

Let $N_{a,b,c}$ be obtained from a triangle by identifying its three
corners with one end of three otherwise disjoint paths of lengths
$a,b,c$, respectively. Lengths count edges, and a path of length zero
adds no vertices. Write $N_k=N_{1,1,k}$. Thus $N_0$ is the bull and
$N_1$ is the net.

\begin{theorem}\label{main}
For each integer $k\ge 1$ there exists $c_k>0$ such that every
$N_k$-free graph $G$ on $n\ge 1$ vertices satisfies
\[
                         h(G)\ge n^{c_k}.
\]
\end{theorem}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,dot/.style={circle,fill=black,inner sep=1.8pt}]
\foreach \dx/\k in {0/1,5.25/4}{
\begin{scope}[xshift=\dx cm]
\coordinate (A) at (0,0);
\coordinate (B) at (-.92,.61);
\coordinate (C) at (-.92,-.61);
\draw[semithick] (A)--(B)--(C)--cycle (B)--(-1.86,.87) (C)--(-1.86,-.87);
\foreach \v in {(A),(B),(C),(-1.86,.87),(-1.86,-.87)} \node[dot] at \v {};
\foreach \j in {1,...,\k} {
\draw[semithick] ({.82*(\j-1)},0)--({.82*\j},0);
\node[dot] at ({.82*\j},0) {};}
\end{scope}}
\end{tikzpicture}
\caption{The net $N_1$ and the graph $N_4$. Deleting the rightmost
vertex of $N_k$ gives $N_{k-1}$.}\label{fig:net}
\end{figure}

The hypothesis allows induced copies of $\overline{N_k}$. Every
induced subgraph of $N_k$ inherits the property, since excluding that
subgraph also excludes $N_k$. For instance, $N_k$ contains an induced
path on $k+3$ vertices. The question studied here arose in the
course of a joint project with Fan Wei on local induced removal~\cite{shiwei}, where the
cost of eliminating a forbidden induced graph is measured by the largest
number of changes incident with any vertex.

\subsection{Related work}
Erd\H{o}s and Hajnal raised the possibility of a power bound
in 1977~\cite[p.~95]{eh77}. For general $H$ they proved that
$h(G)\ge 2^{c_H\sqrt{\log n}}$ for every $n$-vertex $H$-free
graph~\cite{eh}. Buci\'c, Nguyen, Scott and Seymour~\cite{bnss}
improved this bound to $2^{c'_H\sqrt{\log n\log\log n}}$ for
sufficiently large $n$.

Alon, Pach and Solymosi~\cite{aps} proved that the property is
preserved by vertex substitution. This reduces the conjecture to
\emph{prime} graphs, those that cannot be built from smaller graphs
by substitution. Up to complementation the only five-vertex prime
graphs are the bull, the cycle $C_5$ and the path $P_5$
\cite[Section~2]{survey}. Chudnovsky and Safra~\cite{bull} proved
that every $n$-vertex bull-free graph satisfies $h(G)\ge n^{1/4}$.
This is the starting point of our induction. Chudnovsky, Scott,
Seymour and Spirkl~\cite{fivehole} settled $C_5$, and Nguyen,
Scott and Seymour~\cite{nss} settled $P_5$, completing the cases on
at most five vertices.

For the family considered here, Nguyen, Scott and
Seymour~\cite[Theorem~1.10]{ordered} already give a power bound
when \emph{both} $N_k$ and $\overline{N_k}$ are excluded. Indeed,
their theorem applies to a graph and its complement whenever the
graph is a line graph of a forest. The tree obtained by joining
three paths of lengths $2,2,k+1$ at a common endpoint has line
graph $N_k$. Their single-graph criterion~\cite[Theorem~1.3]{ordered}
requires every prime induced subgraph of order $s\ge3$ to have
vertices of degrees $1$ and $s-2$. For $k\ge1$, $N_k$ itself is
prime (Section~\ref{sec:mod}) and has maximum degree
$3<|V(N_k)|-2=k+3$.
Theorem~\ref{main} removes the restriction on $\overline{N_k}$.

Huang, Ju and Zhou~\cite{hjz} proved the conjecture for two
six-vertex graphs, the E-graph and the bird $N_{0,1,2}$.
Tran and Nguyen~\cite{tran} applied the same sparsification method to
another six-vertex graph. For every fixed path, Nguyen, Scott and
Seymour~\cite{nearpaths} obtained the bound $2^{(\log n)^{1-o(1)}}$.
Proofs of the full path result were given by Huang, Zhou and
Zhou~\cite{hzz}, by Nguyen~\cite{nguyenpaths} and in Google
DeepMind's Cogentic manuscript~\cite{cogentic}.

Deleting a short leaf of $N_k$ gives the bird $N_{0,1,k}$, denoted
$S'_{1,2,k}$ by Nguyen~\cite[Theorem~1.3]{nguyenpaths}. Thus
Theorem~\ref{main} recovers the bird, path and linear forest cases
of~\cite[Theorem~1.1]{cogentic} by induced containment, since every
linear forest is induced in a sufficiently long path. Substituting
independent sets for one or both path endpoints gives brooms and
double brooms, and substituting $K_2$ for a bird's short leaf gives
sawtooths~\cite{aps,cogentic}. The spiders $S_{1,2,t}$ for $t\ge2$
contain a claw, so they are not induced subgraphs of any $N_k$.

\subsection{Proof strategy}
To pass from the bird to $N_k$ one needs a private neighbor at the
remaining corner. Since $N_k$ is prime, this step cannot follow by
substitution from smaller graphs. We instead extend the long arm,
starting from the bull. In the step from $N_{k-1}$ to
$N_k$ we distinguish the vertex of $N_{k-1}$ to which the new leaf
must be attached. For the bull it is the unique corner of degree two.
For $k\ge2$ it is the tip of the arm being extended.

Here is the local bound used in the induction. If $R,P$ are disjoint
subsets of $V(G)$, we call the vertices of $R$ \emph{rows} and those of
$P$ \emph{pins}. The \emph{trace} of a row $v$ on $P$ is $N_G(v)\cap P$.
Two disjoint sets are \emph{complete} to one another if all edges
between them are present and \emph{anticomplete} if none are present.
We use the same terminology for a vertex and a set.
\begin{theorem}\label{local}
There is an absolute $d$ with the following property. Let $k\ge1$ and
let $G$ be $N_k$-free. Let $R,P\subseteq V(G)$ be disjoint. Suppose
there is an induced path $e,r_1,\ldots,r_k$ outside $R\cup P$ such that
$e$ is complete to $P$ and anticomplete to $R$, and
$\{r_1,\ldots,r_k\}$ is anticomplete to $R\cup P$. Then
\[
             \bigl|\{N_G(v)\cap P:v\in R\}\bigr|
                    \le (|P|+h(G[R])+2)^d .
\]
\end{theorem}

Why does $h(G[R])$ enter the bound? The \emph{VC-dimension} of $G$
is the largest size of a set $P$ for which every subset of $P$ equals
$N_G(v)\cap P$ for some $v\in V(G)$. Nguyen, Scott and
Seymour~\cite{vc} proved a power bound for graphs of bounded
VC-dimension. Here we can take $P$ and $R$ independent, with a row
$v_S$ for each $S\subseteq P$ and $N_G(v_S)\cap P=S$. Even after
adding the path and its prescribed edges, the graph is bipartite,
hence $N_k$-free, and all $2^{|P|}$ traces occur. Theorem~\ref{local}
shows that many traces force a large homogeneous set among the rows.

To see the source of the restriction, let $a,b,c,f$ induce a path in
this order in $R$. If $p\in P$ is adjacent to just $b,c$ on the path,
then $b,c,p$ form a triangle, $a,f$ are private leaves, and
$p,e,r_1,\ldots,r_{k-1}$ is the third arm. We exploit this forbidden
pattern in two different ways.

For the net, a counting argument allows us to prescribe the adjacencies
of a vertex in $R$ to a fixed number of vertices of $P$ while keeping many
distinct traces on the remaining vertices. When the prescribed
vertices are independent, parity forces two anticomplete sets of rows
with the same traces. When they form a clique, we count the common
omissions of pairs of nonadjacent rows. Both arguments use a structural
fact about incomparable sets indexed by a prime graph.

For $k\ge2$, the rows themselves may contain nets. We count the sets
of vertices of $P$ missed by all six vertices of a net. After we
choose one net for each such set, comparisons between corresponding
positions of different nets force a small number of possible
adjacency patterns. We then use three labeled copies at a time to bound the
number of distinct common omissions. At this point we use the
Erd\H{o}s--Hajnal property of the ordinary net, already established
by the first step of the induction.

The global argument starts with a rooted comb in $\overline G$.
Its teeth give candidate sets of rows and the other teeth supply
the vertices of $P$. Initially the root supplies just one edge of the
required path. We either obtain large parts whose pairwise edge
densities are close to zero or one, or find a new comb with a longer
path. A new comb can have far fewer teeth. At the same path length we
may need to refine a set of small maximum degree repeatedly. We arrange
that the numerical parameter of each such refinement at least squares.
This makes the product of all size losses polynomial in the final
parameter. We finish with the criterion of Huang, Ju and Zhou~\cite{hjz}.

We prove the local estimates in Sections~\ref{sec:mod}--\ref{sec:long}
and the comb estimates in Sections~\ref{sec:comb}--\ref{sec:depth}.
Section~\ref{sec:global} gives the sparsification argument and closes
the induction. In particular the proof of the net case uses only the
first of the two local arguments.

\section{Traces and prime graphs}\label{sec:mod}
All graphs are finite and simple. We write $|G|=|V(G)|$, $G[X]$ for the
subgraph induced by $X$, and $P_t$ for a path on $t$ vertices. A pair
of disjoint sets is \emph{pure} if the sets are complete or anticomplete
to one another. A vertex is \emph{mixed} on a set if it has both a
neighbor and a nonneighbor in it. A stable set is an independent set.

We regard the adjacencies between the rows $R$ and pins $P$ as a
matrix. The \emph{word} of a row $v$ on a set of pins $Y$ is its trace on $Y$.
Its \emph{omission set} is $M_v=Y\setminus N_G(v)$. Projecting a
word to fewer pins means taking its intersection with the retained
set. We count distinct words, so coincident projections count once.
Two pins \emph{distinguish two rows oppositely} if the four entries
form a permutation matrix.

For disjoint sets $X,Z$ in a graph, say that they satisfy the \emph{checkerboard identity}
if for any two vertices of $X$ and two of $Z$ such that the edges between these pairs form
a matching of size two, the adjacency bits within the two pairs agree. Here the adjacency
bit of distinct vertices is $1$ for an edge and $0$ for a nonedge. The following
two lemmas allow us to use this identity even when it holds only on
a submatrix. The first finds a large prime subgraph of the rows.
The second describes the possible incomparable words on a prime graph.

\subsection{A large prime subgraph}
A \emph{module} of a graph is a vertex set such that every outside vertex is complete or
anticomplete to it. A graph of order at least four is \emph{prime} if its only modules are
the empty set, singletons and its vertex set. A partition into nonempty modules gives a
\emph{quotient graph}. Its vertices are the parts, and two parts are adjacent when they are
complete to each other. Choosing one representative from each part gives a
\emph{transversal}, which induces an isomorphic copy of the quotient.

For completeness, $N_k$ is prime for every $k\ge1$. In the net
a module containing two corners must contain their leaves. The
third corner then distinguishes a corner from its leaf and so belongs
to the module, as does its own leaf. Two leaves force their respective
corners, and a corner and a leaf are distinguished by another corner.
Thus the net is prime. To pass from $N_k$ to $N_{k+1}$, add a leaf
$z$ at the old tip $v$. A module intersects $N_k$ in a module of
$N_k$. Since $z$ is mixed on $N_k$, a nontrivial proper module
could only be $\{z,w\}$. For $w=v$ the old neighbor of $v$
distinguishes the pair. For $w\ne v$, we would need $w$ to have
$v$ as its only old neighbor, impossible since the sole old neighbor
of $v$ has degree at least two.

\begin{lemma}\label{lem:transversal}
Let $m\ge2$ rows in a graph have distinct neighborhoods on a disjoint set of $n\ge1$ vertices, called pins. Let
$h$ bound both their clique number and their independence number. Suppose
no pin is adjacent to just the two middle vertices of an induced four-vertex path
of rows. Some induced subgraph of the rows has a partition into
modules whose quotient has at least $m/((4h+2)nh^2)$ vertices and
is prime if it has more than three vertices.
\end{lemma}
\begin{proof}
We use a recursive partition into modules (see Gallai~\cite{gallai}).
On each nonsingleton set $U$ in
a recursive partition tree, start with singleton parts. Distinct parts
are pure to each other, so their relations define a quotient graph.
Whenever its quotient vertices contain a proper module of size at least
two, merge the parts indexed by that module. The merged part is again
a module of the graph on $U$. This procedure ends with at least two
parts, whose quotient has no nontrivial proper module. Make these
parts the children of $U$ and recurse. Two disjoint tree nodes are pure
to each other by the relation between the children of their lowest
common ancestor.

We use the elementary fact that a graph $J$ with no induced
four-vertex path has $|V(J)|\le\alpha(J)\omega(J)$. Such graphs are
called \emph{cographs}. We first recall Seinsche's lemma~\cite{seinsche}.
Every connected cograph on at least two vertices has disconnected
complement. We prove this by induction. The assertion holds on two
vertices. For larger $J$, remove a leaf $v$ of a spanning tree, so
$J-v$ remains connected. By induction its complement has at least two
components. If $\overline J$ were connected, $v$ would have a nonneighbor
in each of those components, and it has a neighbor in some component
by connectivity of $J$. A path in the complement within that component
gives nonadjacent $x,y$ with $v$ adjacent to $x$ and missing $y$.
For a nonneighbor $z$ of $v$ in another component, $v,x,z,y$ induce a
four-vertex path in $J$. This proves the assertion. The size bound now
follows by induction over components of $J$ or of its complement.
Across components one of $\alpha,\omega$ sums and the other takes
its maximum.

Keep only the nonsingleton nodes of the partition tree, and let $t$ be
the number of leaves of the resulting tree. In each of these $t$
disjoint nodes select two distinct vertices. A fixed pin $y$ distinguishes
the selected pair at at most $h^2$ positions. Indeed the relations
between those positions give a graph on representatives. If it had
an induced four-vertex path, at its two middle positions choose a
representative adjacent to $y$, and at its two end positions choose one
missing $y$. Purity preserves the path, contradicting the hypothesis.
The preceding size bound applies to this graph, whose homogeneous
parameters are at most $h$. Every selected pair is distinguished by
some pin, so $t\le nh^2$.

In the tree of nonsingleton nodes the number $b$ of nodes with at
least two children is at most $t-1$. The nodes with exactly one child
form at most $t+b$ maximal chains, since a chain starts at the root or
at a child of a branching node, and the sum of the outdegrees of the
branching nodes is $t+b-1$. At each node of such a chain select one
singleton child from the original tree. Its vertex is either complete or
anticomplete to the unique continuing nonsingleton child and hence has
the same relation to every later selected vertex. The vertices of the
first type form a clique and those of the second type form an independent
set. Thus each chain has at most $2h$ nodes. There are at most
$(1+2h)(t+b)\le(4h+2)nh^2$ nonsingleton nodes in all. Each of the
$m$ rows is a singleton child exactly once. Some node has
at least the displayed number of singleton children. Taking one
representative from every child of that node proves the lemma.
\end{proof}

\subsection{Incomparable sets on a prime graph}
A collection of at least two sets is a \emph{sunflower} if all pairwise intersections equal
a common set $C$, its \emph{core}. The differences from $C$ are its \emph{petals}. An
\emph{antichain} of sets is a family in which no two different sets are comparable by
inclusion.

\begin{lemma}\label{lem:prime}
Let $H$ be a prime graph on a finite set $I$ of at least four rows.
For each $i\in I$ let $F_i$ be a subset of a finite column set $Z$.
Suppose the $F_i$ are pairwise incomparable. For a column $x$ put
$U_x=\{i:x\in F_i\}$. Suppose all pairs between
$U_x\setminus U_y$ and $U_y\setminus U_x$ have the same adjacency
bit in $H$, for each $x,y\in Z$. Then either the $F_i$ have a common
core and pairwise disjoint nonempty petals, or their complements in $Z$
do. The hypothesis on adjacency bits holds under the full checkerboard
identity, since each such bit equals the adjacency bit of $x,y$.
\end{lemma}
\begin{proof}
Write $e(i,j)$ for adjacency in $H$. The support of a column is the set of rows containing
it. Call a vertex uniform on a set if it is complete or anticomplete to the set. Whenever
two rows use two columns
in opposite ways, their adjacency is determined by the unordered pair
of columns. Complementing every column preserves this property.

We need a weak form of the prime extension theorem of Ehrenfeucht
and Rozenberg~\cite{er} and Schmerl and Trotter~\cite[Theorem~2.2]{st}.
We include the argument for the claim in the proof of the latter
theorem. By Lemma~\ref{lem:transversal} and its proof, a prime graph
of order at least four contains an induced $P_4$. Indeed, it and its complement
are connected, since any proper nonsingleton component is a module and every
pair is a module in an edgeless graph.

In a prime graph $J$, any proper induced prime set $W$ of size at least
four can be enlarged by one or two vertices while staying prime. If
no single vertex works, intersect a nontrivial proper module of
$J[W\cup\{x\}]$ with $W$. It follows that each $x\notin W$ is either
uniform on $W$ or agrees with some $i\in W$ on $W\setminus\{i\}$.
In the latter case call it a copy of $i$. The type is unique, since
every $i$ is mixed on $W\setminus\{i\}$ and each pair of vertices in
$W$ is distinguished by another vertex in $W$, by primeness.
If $x,y$ copy different $i,j$ and $e(x,y)\ne e(i,j)$, then
$W\cup\{x,y\}$ is prime. The same holds for a uniform $x$ of bit $b$
and a copy $y$ if $e(x,y)\ne b$. Indeed a module intersects $W$ in
the empty set, one vertex, or all of $W$. In the first case the only
nonsingleton candidate $\{x,y\}$ is distinguished on $W$. In the
second case it can only be a copy together with its original, and
the discrepant edge distinguishes them. In the last case a mixed
outside vertex must belong to the module, and any remaining uniform
vertex distinguishes it by the discrepant edge. If neither two-vertex
extension exists, every nonempty copy class together with its original
is a proper module of $J$. If there are no copies, $W$ itself is a
proper module. This proves the enlargement assertion. Thus an induced
$P_4$ can be grown to the full prime graph through prime sets by adding
at most two vertices at each step.

We first check the conclusion on a path $1$--$2$--$3$--$4$. On a triple inducing
one or two edges call the unique row having the same adjacency to both others the
\emph{middle row}. Let $S_1$ be the set of indices on the triple admitting
a singleton column support, and $S_2$ those admitting a column support
that misses just that index. A row other than the middle row cannot belong to both
$S_1$ and $S_2$, since those two columns would give it equal adjacencies
to the other rows. For distinct $i,j$, incomparability implies
$i\in S_1$ or $j\in S_2$. If $S_1$ misses exactly one index then
both other indices belong to $S_1\cap S_2$, which is impossible.
If $S_1$ misses at least two indices then $S_2$ is the entire triple.
Consequently either every singleton occurs and only the middle row
can be missed alone (sign $+$), or the complementary rule holds
(sign $-$).

Order the four signs by the deleted path vertex. Complement the
columns so the first sign is $+$. The table lists every allowed
nonconstant support on the path. Its entries are obtained by
restricting each of the fourteen nonconstant supports to each
triple and applying its sign rule. A string such as $12$ denotes $\{1,2\}$, and commas
separate supports. For example, for a $+$ triple a
two-element restriction must miss the middle row.
\[
\begin{array}{c|l@{\qquad}c|l}
++++&1,2,3,4 & +++-&2,12,4\\
++-+&3,4,24 & ++--&12,4,24,234\\
+-++&1,2,13 & +-+-&2,12,13,124\\
+--+&14 & +---&12,124,234
\end{array}
\]
In reading order, the seven lists after $++++$ give $F_i\subseteq F_j$
for $(i,j)$ respectively equal to
$(1,2),(1,2),(1,2),(3,1),(3,1),(1,4),(1,2)$.
For $++++$, all nonconstant supports are singletons. Incomparability
ensures every row has a nonempty petal.

For an enlargement step, write $W$ for the old prime set and $J$ for
the enlarged prime set with one or two extra rows. By complementing
if needed, write the old words as $C\cup E_i$ with disjoint nonempty
petals $E_i$. A column outside $C\cup\bigcup_i E_i$ is called fresh.
For a new row $z$ put $P(z)=\{i:F_z\cap E_i\ne\emptyset\}$.
If $i\notin P(z)$ and $j\in P(z)$, comparison on a column of $E_i$
and one of $F_z\cap E_j$ gives $e(z,i)=e(j,i)$. Thus a nonempty
proper $P(z)$ is a module of $H[W]$, hence is a singleton.

If $P(z)=W$, all old petals are contained in $F_z$. Indeed, if some
column of $E_i$ is missing, pairing it with a column of $F_z\cap E_j$
for each $j\ne i$ gives $e(z,i)=e(j,i)$ for all $j\ne i$,
contradicting mixedness of $i$ on $W\setminus\{i\}$. By
incomparability $z$ misses some $c\in C$. Comparing $z$ to any
$i\ne j$ on $c$ and a column of $E_j$ shows that $z$ is uniform on
$W$, since for any two indices one can take the same $j$ outside them.

If $P(z)=\{i\}$, incomparability with $i$ gives $z$ a fresh column.
It contains all of $C$, since a missing core column and a fresh column
would make $z$ uniform on $W$, whereas $e(z,j)=e(i,j)$ for $j\ne i$.
Let $V_i$ consist of $i$ and all new rows of this type. These sets are
modules in $H[J]$. Between $V_i$ and $V_j$ columns in the respective
old petals give the common bit $e(i,j)$. If $P(t)=\emptyset$ and
$z\in V_i$, take a column in $F_z\cap E_i$ and one in
$F_t\setminus F_z$. The latter is fresh because $C\subseteq F_z$.
These columns give $e(t,z)=e(t,i)$. If $P(t)=W$, use instead a core
column missed by $t$ and a column of $E_j$ for $j\ne i$. Primeness
gives $V_i=\{i\}$.

Every new row with $P(z)=\emptyset$ has a fresh column by
incomparability. Call such a row ordinary if it contains $C$.
A row of this type missing some core column is uniform on $W$, as
witnessed by that column and a fresh column. Rows with $P(z)=W$
were also shown uniform on $W$. Some new row $t$ is mixed on $W$,
since otherwise $W$ is a module in $H[J]$. Hence $t$ is ordinary.
If there is a second new row $z$ with $P(z)=W$, a core column
missed by $z$ and a column of $E_j$ compare $z$ to $t$ with the
same bit as to any old $i\ne j$. If instead $P(z)=\emptyset$
and $z$ misses a core column, it shares no fresh column with $t$.
A shared fresh column paired with a column from each $E_i$ would
give $e(t,i)=e(z,i)$ throughout $W$, contrary to mixedness of $t$.
A fresh column of $z$ and its missing core column now give
$e(z,t)=e(z,i)$ for every $i\in W$. In both cases $z$ is uniform
on $J\setminus\{z\}$, contrary to primeness. All new rows are
therefore ordinary. If there are two, their fresh columns are
disjoint, since a shared column paired with each $E_i$ would make
the two new rows a module. Their fresh columns supply the new petals,
completing the induction.
\end{proof}

\section{The trace bound for the net}\label{sec:reduction}
Assume in this section and the next two that $G$ is net-free.
The rows and pins have two vertices $e,r$ outside them, with
$er\in E(G)$, such that $e$ is complete to the pins and anticomplete
to the rows and $r$ is anticomplete to both sets. A private leaf at a
corner of a triangle is a vertex adjacent to just that corner among
the three. A rank of a family of sets consists of the members of a
fixed cardinality.

\begin{lemma}\label{lem:rootrules}
\leavevmode
\begin{enumerate}
\item If two adjacent pins distinguish two rows oppositely, the rows
are adjacent.
\item No pin is adjacent to precisely the two middle vertices of an
induced four-vertex path of rows.
\end{enumerate}
\end{lemma}
\begin{proof}
In the first case the pins and $e$ form a triangle. If the rows were
nonadjacent they and $r$ would be three pairwise nonadjacent private
leaves. In the second case the pin and the two middle vertices form
a triangle with private leaves $e$ and the two ends of the path.
The required nonedges follow from the conditions on $e,r$ and the
fact that the path is induced.
\end{proof}

Let $Y$ be a set of pins. Given additional distinct pins $t_1,\ldots,t_j$ outside $Y$, call
them \emph{free for} $\F\subseteq 2^Y$ on a row set $R$ if for every $S\in\F$ and every
$\sigma\in\{0,1\}^j$ there is $v\in R$ with $N_G(v)\cap Y=S$ and with $v$ adjacent to $t_i$
exactly when $\sigma_i=1$. We call these prescribed vertices \emph{tags}. A \emph{layer} is
the set of selected rows realizing one fixed assignment on the tags. One may choose one row
per word and assignment. A positive coordinate is one at which the entry is $1$.
Restricting the row set can only decrease its clique and independence numbers. Forgetting
coordinates preserves all retained witnesses and their tag assignments.

\begin{theorem}[Trace bound]\label{thm:trace}
Under the above hypotheses let $R$ be any subset of the rows
and $Y$ any set of $N$ pins. Put $h=h(G[R])$. The number of
distinct traces of $R$ on $Y$ is at most
\[
               (N+h+2)^D,\qquad D=40+130\cdot2^{40}.
\]
\end{theorem}

The next lemma uses the coordinate deletion argument familiar from
the Sauer--Shelah lemma~\cite{sauer,shelah}. Here the projected words
with both extensions retain all assignments on the earlier free pins.

\begin{lemma}[Deleting a coordinate]\label{lem:free}
Fix $h\ge1$ and an integer $d\ge1$. Suppose that on every set of at most $N$ residual pins
a family with $d$ free pins and $h(G[R])\le h$ has at most $M\ge1$ words. Then an arbitrary
family on $N$ pins with the same bound on $h(G[R])$ has at most $(N+1)^d M$ words.
\end{lemma}
\begin{proof}
Write $f_j(s)$ for the maximum number of words on $s$ residual pins with $j$ free pins and
homogeneous number at most $h$, taking zero if there is no such example. For $s\ge1$,
forget one residual coordinate. Every projected word gives one original word, and every
projected word that occurs with both bits gives one additional original word. On the latter
collection the forgotten coordinate is free together with the original $j$ coordinates.
Hence
\[
                 f_j(s)\le f_j(s-1)+ f_{j+1}(s-1),
                 \qquad f_j(0)\le1.
\]
A uniform upper bound $M'\ge1$ on $f_{j+1}(s)$ for $0\le s\le N$ gives
$f_j(s)\le1+sM'\le(N+1)M'$ in the same range. Iterating from $j=d-1$ to $0$ proves the
lemma.
\end{proof}

\begin{proof}[Reduction of Theorem~\ref{thm:trace} to two cases]
We may assume $R,Y\ne\varnothing$. By Lemma~\ref{lem:free} it suffices to consider families
with $d=40$ free pins. Take such a family and partition the residual set $Y$ according to
the adjacency pattern of each pin to these $40$ vertices. There are at most $2^{40}$
classes. For each nonempty class $Y'$ at least $20$ tags are either all complete or all
anticomplete to $Y'$. Among them are four forming a clique or four forming an independent
set. Indeed the standard Ramsey recurrence $R(s,t)\le R(s-1,t)+R(s,t-1)$, obtained by
separating neighbors and nonneighbors of one vertex, gives $R(4,4)\le\binom{6}{3}=20$. The
projection of $\F$ on $Y'$ retains every assignment on the four chosen tags.

Four independent tags of either sign give at most $(N+h+2)^{18}$ projected words by
Theorem~\ref{thm:stablecase}. For clique tags complete to $Y'$, three suffice and
Theorem~\ref{thm:cliquecase} gives at most $(N+h+2)^{130}$ words. Finally, suppose clique
tags are anticomplete to $Y'$. Keep one witness per projected word adjacent to the first
tag and nonadjacent to the second. On these witnesses and $Y'$ the checkerboard identity
holds. One direction is Lemma~\ref{lem:rootrules}. For the other, an adjacent pair of
witnesses together with the first tag forms a triangle. Two oppositely distinguishing
nonadjacent pins and the second tag would be its three private leaves.
Lemma~\ref{lem:cbwords} bounds this projection by
\[
   (N+1)(4h+2)Nh^2\max\{3,N\}\le (N+h+2)^{130}.
\]
A word is determined by its projections on all classes. Multiplying the bounds, then
applying Lemma~\ref{lem:free}, gives
\[
 (N+1)^{40}(N+h+2)^{130\cdot2^{40}}\le (N+h+2)^D.
\]
It remains to prove the two asserted bounds, which we do in the next two sections.
\end{proof}

\section{The independent-set case}\label{sec:stable}

The two rules of Lemma~\ref{lem:rootrules} still apply. We first
count the words when the checkerboard identity holds. For integers
$n,h\ge1$ put
\[
 D_h(n)=(4h+2)nh^2,\qquad
 K_h(n)=(n+1)D_h(n)\max\{3,n\}.
\]

\begin{lemma}\label{lem:cbwords}
Let $X$ be a set of rows and let $Y$ be a set of at most $n$
pins, with $h(G[X])\le h$. Assume that whenever two
rows and two vertices of $Y$ have precisely a matching of size two between them,
the adjacency of the two rows equals the adjacency of the two pins. Then $X$ has at most
$K_h(n)$ distinct words on $Y$.
\end{lemma}
\begin{proof}
Choose one representative per word, and partition them by the number
of neighbors in $Y$, giving at most $n+1$ classes. In a class of size $m\ge2$ the
words are distinct and pairwise incomparable. The second part of Lemma~\ref{lem:rootrules} applies. By
Lemma~\ref{lem:transversal} there is an induced transversal of size
$t\ge m/D_h(n)$, prime if $t>3$. In that case Lemma~\ref{lem:prime}
applies by the assumed checkerboard identity. Either the words of
the transversal or their complements have pairwise disjoint nonempty
petals. Hence $t\le |Y|\le n$. Thus $m\le D_h(n)\max\{3,n\}$ in all
cases, including a singleton class. Summing proves the bound.
\end{proof}

\begin{theorem}\label{thm:stablecase}
Let $Y$ consist of $N$ pins and let $s_0,p_1,p_2,p_3$ be
four further pins forming an independent set. Suppose that
each of the four is complete to $Y$, or that each of the four is
anticomplete to $Y$. Let $\mathcal F$ be a family of words on $Y$
all of whose extensions on these four vertices are witnessed by a
set of rows with homogeneous number at most $h$. Then
\[
                     |\mathcal F|\le (N+h+2)^{18}.
\]
\end{theorem}
\begin{proof}
We may suppose $N,h\ge1$ and $\mathcal F\ne\varnothing$. For each
word take its three witnesses with positive coordinates precisely
$s_0,p_i$ among the four vertices, one witness in each layer $i$.

We will use the following parity observation. Suppose three rows
$a_1,a_2,a_3$ have a common neighbor $s_0$ and there are three
pairwise nonadjacent vertices $u_i$, all nonadjacent to $s_0$, such that
$u_i$ has just $a_i$ as a neighbor among the rows. Then the three
rows span an even number of edges. A triangle on them would have the
three $u_i$ as leaves of a net. If their only edge were $a_1a_2$,
the triangle $s_0,a_1,a_2$ would have leaves $a_3,u_1,u_2$.
Permuting the three indices handles each possible single edge.

In particular every triple from different layers has even edge parity,
using $u_i=p_i$. Give one base vertex per layer a bit so that the
three cross-edge indicators are the sums modulo two of the corresponding
bits. This is possible by even parity. Label each other vertex by the
unique bit compatible with its edges to the bases of the other two
layers. These two prescriptions agree by parity on its triple with
those bases. Any pair in different layers now has adjacency equal to
the sum of its labels, by parity with the base in the third layer.
Retain a subfamily of at least $|\mathcal F|/8$ words whose three
copies have the same ordered triple of labels across all retained words.
At least two positions in this fixed triple are equal. Call the
corresponding layers $A,A'$, and their private tag vertices $p,p'$,
respectively. All edges between $A$ and $A'$ are absent.

If the four vertices are complete to $Y$, two surviving words differing
at $y$ give a row $a\in A$ adjacent to $y$ and a row $b'\in A'$ nonadjacent to $y$.
The pins $y,p'$ distinguish $a,b'$ in opposite ways and
are adjacent. This contradicts the first assertion of Lemma~\ref{lem:rootrules} for $a,b'$.
Thus $|\mathcal F|\le8$ in this case.

Suppose henceforth that the four vertices are anticomplete to $Y$.
Retain one rank of words of maximum size, measured by the number of
omitted vertices. Its size $m$ is at least $|\mathcal F|/[8(N+1)]$.
It suffices to bound $m$. For $m\ge2$,
Lemma~\ref{lem:transversal} in layer $A$ gives a transversal $R$ of
size $t\ge m/D_h(N)$. If $t\le3$ we already have $m\le3D_h(N)$.
Otherwise $G[R]$ is prime. Keep its copies $R'$ in $A'$, with
$a'\in R'$ denoting the copy of $a\in R$. The omitted sets of the
rows of $R$ are pairwise incomparable, since they were distinct and
of one rank. Discard columns constant on $R$, and retain just one
vertex for each distinct remaining column. Denote these pins by $Y_0$. On $Y_0$ the omitted
sets $M_a$ are still pairwise
incomparable. Indeed, a vertex in either difference of two original sets was
in a nonconstant column and its representative lies in the same
difference. Each $y\in Y_0$ has a nonempty proper omitted support
$O_y=\{a\in R:y\in M_a\}$, distinct for distinct $y$.

Join $i,j\in Y_0$ in an auxiliary graph $C$ when some row of $R$
omits both. If $i,j$ have incomparable supports, there are opposite
distinguishers in $R$. Taking one of them in $R'$ gives two
nonadjacent opposite distinguishers. Lemma~\ref{lem:rootrules} implies
$ij\notin E(G)$. In particular, every actual pin edge joins two
vertices with strictly nested omitted supports.

If $ab$ is a row edge, there is no $C$-edge from $M_a\setminus M_b$
to $M_b\setminus M_a$. Indeed, let $i,j$ lie in the two differences,
respectively. They have incomparable supports and hence are nonadjacent in $G$. If $w$
omits both, the rows $a,b,w'$ have common
neighbor $s_0$ and private vertices $j,i,p'$ with the properties of
the parity observation. As $w'$ is adjacent to neither $a$ nor $b$, this rules out $ab$.
Consequently, on any clique $L$ of $C$, the rows of $R$ have at most
$(N+1)h$ different words. In each rank of the projection on $L$,
two distinct words have opposite witnesses in $L$ and so are represented
by nonadjacent rows. One representative per word in the rank forms
an independent set of size at most $h$.

We next record the constraint of a row path $a$--$b$--$v$ with
nonadjacent ends. If $y\in (M_b\cap M_v)\setminus M_a$ and
$x\in M_v\setminus M_b$, then
\[
                xy\in E(G),\qquad O_x\subsetneq O_y.                 \tag{*}
\]
Indeed $x$ cannot be in $M_a\setminus M_b$, since the row $v$ omits $x,y$,
contradicting the preceding property of the edge $ab$. Thus $x$
is adjacent to $a,b$ and nonadjacent to $v$, while $y$ is adjacent only to $a$ of these three.
If $xy$ were absent, the triangle $x,a,b$ would have the three
private leaves $b',y,v$, respectively. Here $b'$ is adjacent to $x$ and anticomplete to
$\{y\}\cup R$. This gives $xy\in E(G)$. Its
supports are comparable, and $b\in O_y\setminus O_x$ gives the
strict inclusion. Whenever $b\ne v$ there is an $x$ in the stated
difference by incomparability of the row words.

Write $x\prec y$ when $xy\in E(G)$ and $O_x\subsetneq O_y$.
This is a strict partial order. To see transitivity, suppose
$x\prec y\prec z$ but $xz$ is absent. Choose $a\in O_z\setminus O_y$
and $b\in O_y\setminus O_x$. The triangle $x,y,a$ has private
leaves $b',z,p$, respectively. In particular $b'$ is nonadjacent to $z$
because $O_y\subset O_z$, and $p$ is anticomplete to $\{b'\}$ and all residual pins.
This contradiction forces $xz\in E(G)$, with the required orientation.

For $y\in Y_0$ put
\[
             Z_y=O_y\setminus\bigcup_{x\prec y}O_x .
\]
Every row with any omission belongs to some $Z_y$, by choosing a
minimal pin among its omissions. There is at most one row with no
omission. If $y$ has no predecessor, each component of $G[O_y]$
is a module in $G[R]$. Every row of $O_y$ outside the component is anticomplete to it. If a
row $a\notin O_y$ were mixed on it, there
would be adjacent $b,v$ in the component with $ab$ an edge and
$av$ a nonedge. Applying $(*)$ gives a predecessor of $y$.
Every component is proper because $O_y\ne R$, so primeness makes
these components singletons. Thus $|Z_y|\le h$.

If $y$ has a predecessor, fix $x_0\prec y$. On $Z_y$, all rows are adjacent to $x_0$ and
nonadjacent to $y$. A pin $z$ varying on $Z_y$ must be nonadjacent to $y$. Indeed,
an actual edge would give either $z\prec y$, in which case every
row in $Z_y$ is adjacent to $z$, or $y\prec z$, in which case all omit it.
Among the varying pins let $L$ consist of the neighbors of $x_0$.
For $z\in L$, we have $x_0\prec z$, since $O_z\subsetneq O_{x_0}$
would make $z$ constant on $Z_y$. Any row in the nonempty $O_{x_0}$
therefore omits every vertex in $L$. This makes $L$ a clique of
$C$, giving at most $(N+1)h$ projections on $L$.

The remaining varying pins are nonadjacent to both $x_0$ and $y$. On these pins
and the rows of $Z_y$ the full checkerboard identity holds. On
nonadjacent rows Lemma~\ref{lem:rootrules} applies. If adjacent rows $a,b$
had opposite nonadjacent witnesses $i,j$, the triangle $x_0,a,b$
would have private leaves $y,i,j$ (interchanging $i,j$ if needed).
Thus Lemma~\ref{lem:cbwords} bounds the number of projections on
these remaining pins by $K_h(N)$. The two projections determine
the word of any row in $Z_y$, since all other pins are constant
there. Summing the bounds gives
\[
 |R|\le 1+N\max\{h,(N+1)hK_h(N)\}.
\]
Combining with the small transversal and singleton cases yields
\[
 |\mathcal F|\le
 8(N+1)D_h(N)\max\{3,\,1+N\max\{h,(N+1)hK_h(N)\}\}.
\]
For $d=N+h+2\ge4$, we have $D_h(N)\le4d^4$ and
$K_h(N)\le4d^6$. The last display is at most
$160d^{14}\le d^{18}$, as claimed.
\end{proof}

\section{The clique case}\label{sec:clique}
In this section the free vertices form a clique complete to the residual pins. The proof
counts the distinct intersections of the omission words of nonadjacent rows. At a fixed
rank, two distinct words differ in both directions. Choose a pin from each difference. We
bound the possible common omissions first on the neighbors of these pins, and then on the
pins adjacent to neither.

\begin{theorem}\label{thm:cliquecase}
Fix a set of rows $A$, a set $Y$ of $N$ pins, and
three further pins which in $G$ form a clique
complete to $Y$. Suppose that for each $S\in\F\subseteq 2^Y$ and
each of the eight tag patterns there is a chosen row of $A$ with
that pattern and neighborhood $S$ on $Y$. Here the tag pattern of a row is its three
adjacency bits on the specified clique. Let $R$ consist of
these rows and put $h=\max\{\alpha(G[R]),\omega(G[R])\}$.
Then $|\F|\le(N+h+2)^{130}$.
\end{theorem}

\begin{proof}
We can assume $n=N\ge1$ and $\F\ne\varnothing$. All adjacencies
below are in $G$. Write $M_v$ for the set of pins in the current subset of $Y$ nonadjacent to row $v$.
An omission word means the set $M_v$. Projection means intersection
with the indicated set of pins. Fix the layer with tag pattern $100$. We count words in that layer,
retaining one row for each distinct word.

We use three consequences of the assumptions.
\begin{enumerate}
\item If two pins distinguish two rows oppositely and the pins
are adjacent, the rows are adjacent. This is Lemma~\ref{lem:rootrules}(1), including when the pins are tags.
\item No stable triple of pins in $Y$ admits all three singleton
patterns among the words of $\F$. The three layers adjacent to exactly one tag are
pairwise complete by the first rule. If all three patterns occurred, take a witness for each in a
different layer. These rows form a triangle and the stable triple
gives its three private leaves.
\item No pin is adjacent to just the two middle vertices of an induced
four-vertex path of rows. The middle vertices and the pin
would make a triangle with the ends and $e$ as leaves.
\end{enumerate}
All three rules persist upon restricting the counted rows and pins.
For the second rule the original tag copies are still available.

Set
\[
 u=n+h+2,\qquad L=(n+1)h,\qquad Z=(n+1)L .
\]
Whenever two oppositely distinguishing pins on a ground set must
be adjacent, the number of projected words is at most $L$.
Indeed distinct words of the same cardinality give a clique of rows
by the first rule.

\paragraph{Opposite classes and common omissions.}
Fix pins $p,q$. Let $A_0$ consist of rows nonadjacent to $p$ and adjacent to
$q$, and $B_0$ of rows adjacent to $p$ and nonadjacent to $q$. Across
$A_0,B_0$ the checkerboard identity holds. If two
rows on each side have two crossing edges forming a matching and
no other crossing edges, then the two internal adjacency indicators
are equal. Otherwise these four rows induce a path, with both
middle rows on one side. One of $p,q$ is adjacent to exactly the middles.

For every nonadjacent $a\in A_0,b\in B_0$, their words agree on
$E=N(p)\cap N(q)$ within the current ground excluding $p,q$.
A difference there would oppose one of $p,q$ on an adjacent pair
of pins. There are at most $Z$ such common words. To see this,
take one nonadjacent pair $a_i,b_i$ per distinct common word of
one cardinality. All $a_i b_j$ with $i\ne j$ are edges, and the
checkerboard identity gives $a_i a_j\in E(G)$ if and only if
$b_i b_j\in E(G)$. Denote this common graph on indices by $Q$.
If a pin of $E$ is omitted at $i$ and present at two distinct $Q$-nonneighbors
$j,k$ of $i$, then $a_i,b_j,a_k,b_i$ is an induced path on which
it is adjacent to just the middles. Every $Q$-nonneighbor represents a different
word of the same cardinality as $i$, so it contains some pin omitted
at $i$. The complement degree is at most $n$. Greedy coloring of
the complement gives at most $(n+1)h$ indices. Summing over
cardinalities proves the bound $Z$.

\emph{Counting principle.} In a layer of distinct
equal-cardinality omission words, give each row nonedge $ab$ the
set $M_a\cap M_b$ as its color. If at most $J$ colors occur,
the layer has at most $h(1+nJ)$ rows. Rows incident with no nonedge
form a clique. Assign every other row an inclusion-maximal incident
color $C$. If two rows assigned $C$ are nonadjacent, their
intersection contains $C$ and hence equals $C$. Each assigned row
has an omitted pin outside $C$, since its word and the other word
on a nonedge of that color are distinct and of equal size. Grouping
the rows assigned $C$ by one such pin partitions them into at most
$n$ cliques.

\paragraph{A preliminary polynomial bound.}
For an arbitrary family of representative rows let $O_y$ be the
rows omitting pin $y$. Suppose it satisfies
\begin{equation}\label{eq:overlap}
 O_x\cap O_y\ne\varnothing,\quad
 O_x\not\subseteq O_y,\quad O_y\not\subseteq O_x
 \quad\Longrightarrow\quad xy\in E(G).                 
\end{equation}
This property survives row restriction. An intersection and two
exclusive witnesses in a subfamily are also witnesses in the
original family. Its number of distinct words is at most
\begin{equation}\label{eq:precount}
                  P=(n+1)h(1+n^3 Z L^2)\le u^{13}.       
\end{equation}
Take one rank and two nonadjacent rows $a,b$, choosing
$p\in M_a\setminus M_b,\ q\in M_b\setminus M_a$.
For a pin $p$ used this way, let $U_p=\{y:O_p\subseteq O_y\}$.
Every pin in $U_p$ is omitted by any one row omitting $p$.
Thus opposite distinguishers in $U_p$ are adjacent by \eqref{eq:overlap},
and projections on $U_p$ number at most $L$.
If $y\in M_a\cap M_b$ is nonadjacent to $p$, then $O_y$ and $O_p$
intersect at $a$. By \eqref{eq:overlap} they are comparable, and $b$ proves
$O_p\subseteq O_y$. The analogous statement holds for $q$.
Consequently the entire intersection is the union of its common
word on $E$, $M_b\cap U_p$, and $M_a\cap U_q$. There are at most
$n^2 Z L^2$ colors. The counting principle, summed over ranks,
gives \eqref{eq:precount}.

\paragraph{Counting all intersections on a rank.}
Return to the original family and fix a rank of omission words.
As before, every nonedge has opposite pins $p,q$ and its endpoints
can be called $a\in A_0,b\in B_0$. Besides $E$, split the remaining
pins into those adjacent only to $p$, those adjacent only to $q$, and the set
$D$ of pins adjacent to neither.

On the part adjacent only to $p$, $M_b\subseteq M_a$ after projection,
by the first rule. The projected $B_0$ words participating in such
nonedges satisfy \eqref{eq:overlap}. Indeed if $b$ omits $x,y$, a nonadjacent
partner $a$ also omits them and is adjacent to $q$. If $x,y$ were nonadjacent
and two $B_0$ rows distinguished them oppositely, then $q,x,y$
would admit the three forbidden singletons. Thus the projection of
the common omission on this part has at most $P$ possibilities.
The part adjacent only to $q$ has the same bound with the roles exchanged.
It remains to count the distinct sets
\begin{equation}\label{eq:dark}
        C(a,b)=M_a\cap M_b\cap D,\qquad
        a\in A_0,\ b\in B_0,\ ab\notin E(G).              
\end{equation}
In the following argument all omission words are projected to $D$
unless a different ground is specified.

For fixed $a\in A_0$, the number of $B_0$ projections on $M_a$ is
at most $L$. Opposite distinguishers there must be adjacent, since
$a$ is adjacent to $q$, the $B_0$ rows are not, and $q$ is anticomplete to $D$.
There is a symmetric bound on $M_b$ for fixed $b\in B_0$.
On the omission set $M_v$ of any fixed endpoint, the sets \eqref{eq:dark}
therefore have at most $L^2$ projections. For example if $v\in A_0$,
first choose $X=M_b\cap M_v$ in at most $L$ ways. For each such $X$,
one fixed $B_0$ row omits all of $X$, so there are at most $L$
possibilities for $M_a\cap X$.

\paragraph{Anticomplete subfamilies.}
If $A'\subseteq A_0,B'\subseteq B_0$ are anticomplete, then the
number of distinct $M_a\cap M_b$ for $a\in A',b\in B'$ is at most
\begin{equation}\label{eq:rect}
                            T=1+n^2L^2.                    
\end{equation}
Write $A_x,B_x$ for the omission supports of $x$ on $A',B'$.
Fix a nonempty intersection $C=M_a\cap M_b$. For $x,y\in C$,
if $A_x,A_y$ are incomparable then $xy$ is an edge. Indeed, the row $b$ is adjacent to $p$
and omits both pins, while the two $A'$ witnesses are nonadjacent to $p$.
In that case $B_x=B_y$, because any $B'$ row distinguishing the
pins opposes one of those $A'$ witnesses on an adjacent pair,
contrary to anticompleteness. The symmetric implication also holds.
Choose $s,t\in C$ with $A_s$ inclusion-minimal and $B_t$
inclusion-minimal among the respective supports of pins in $C$.
Outside the two sets
\[
                  \{x:B_x=B_s\},\qquad \{x:A_x=A_t\},
\]
membership in $C$ is equivalent to $A_s\subseteq A_x$ and
$B_t\subseteq B_x$. Necessity follows from minimality and the
two implications just proved. Sufficiency follows since
$a\in A_s,b\in B_t$. On the first exceptional set every pin
is omitted by $b$, and the varying $A'$ projection has at most
$L$ values, uniformly for that fixed set. On the second one the
symmetric bound holds. Choosing $s,t$ and the two projections
proves \eqref{eq:rect}, including the empty intersection.

\paragraph{Selecting pairs.}
Let $m$ be the number of distinct sets in \eqref{eq:dark} and $q_0=u^{24}$. Suppose
$m>2+L^8q_0^3$. Choose one nonedge per distinct set, and sample
$q_0$ of them uniformly without replacement. For two fixed indices
$j,k$, at most $L^8$ of the distinct sets are contained in
$M_{a_j}\cup M_{b_j}\cup M_{a_k}\cup M_{b_k}$, by the four
projection bounds $L^2$. Thus the expected number of ordered
distinct triples $i,j,k$ in the sample for which $C_i$ is so
contained is at most $L^8q_0^3/(m-2)<1$. Fix a sample with none.
Write $A_*=\{a_i\}$ and $B_*=\{b_i\}$ for its two sets of endpoints. Its $a_i$ are distinct
and its $b_i$ are distinct, since repeated
endpoints would give such a containment. For any distinct $i,j,k$
there is a pin nonadjacent to both endpoints at $i$ and adjacent to all
endpoints at $j,k$. In particular an induced path from $a_i$ to
$b_i$ with one middle vertex at $j$ and one at $k$ is forbidden
by the third rule.

Order the sampled indices by inclusion of the neighborhoods of
$a_i$ on $B_*$, ordering equal neighborhoods
by any fixed tie-break. Every chain has length at most $2hT$.
Indeed renumber a chain $1,\ldots,d$ by increasing inclusion.
Within this chain $a_i b_j$ is an edge exactly when $i>s_j$,
where $j\le s_j\le d$, by the missing diagonal. In a family of
pairwise intersecting intervals $[j,s_j]$, the largest left endpoint is at most the
smallest right endpoint. Hence the selected $A_*,B_*$ sides are anticomplete, so there are
at most $T$ intervals by
\eqref{eq:rect} and the distinct $C_i$. The whole system partitions into at
most $T$ families of disjoint intervals. Assign intervals by
increasing left end to an available class, since at most $T-1$
earlier intervals cover the new left end. Within a disjoint
family in its natural order, $a_j b_i$ is an edge exactly when
$i<j$. For $i<j<k$, the path $a_j,b_i,a_k,b_j$ would be induced
if both $b_i b_j$ and $a_j a_k$ were absent. Thus the indices $j$
with an earlier $B$-nonneighbor form an $A$-clique, and the rest
form a $B$-clique. This bounds each disjoint family by $2h$.

Grouping indices by the maximum chain length ending there gives
an antichain of size $k_0\ge q_0/(2hT)$. Its $A$ rows have
pairwise incomparable profiles on $B_*$. They
also have distinct words on the original $Y$. If $k_0\ge2$,
Lemma~\ref{lem:transversal} gives a quotient transversal of size
at least $k_0/W$, where $W=(4h+2)nh^2$. If it has more than
three vertices it is prime. Apply Lemma~\ref{lem:prime} to its
$A$ rows with $B_*$ as its column set. The
checkerboard identity holds on this rectangle, and all these
profiles are still incomparable. In particular, each matched
$b_i$ on the transversal is adjacent to at most one selected $A$ row, or
it is nonadjacent to at most one.

Among indices of the first kind the crossing edges number at most
the number of indices. Every induced subset has this same bound,
so the index graph joining $i,j$ if $a_i b_j$ or $a_j b_i$ is
an edge is $3$-colorable by repeatedly removing a vertex of
degree at most two. Each color class gives an anticomplete
rectangle, hence there are at most $3T$ such indices. For the
remaining indices each $b_i$ is nonadjacent only to $a_i$. The checkerboard
identity makes the two interior graphs on these indices identical.
If $i$ has distinct interior nonneighbors $j,k$, then
$a_i,b_j,a_k,b_i$ is the forbidden induced path. The interior
complement therefore has maximum degree one, giving at most $2h$
indices. In all cases, including small transversals and $k_0=1$,
\[
       q_0\le (2hT)\,W(3T+2h+4).
\]
But $T\le u^7$, $2hT\le u^9$, $W\le u^5$, and
$3T+2h+4\le u^9$. This contradicts $q_0=u^{24}$.
Consequently \eqref{eq:dark} has at most $2+L^8u^{72}\le u^{89}$ values.

For the original rank the number of nonedge colors is at most
\[
             n^2\, Z\, P^2\,u^{89}\le u^{120}.
\]
Here $p,q$ never belong to their pair's common omission, and
the four parts account for every other pin. Applying the counting
principle and summing the at most $n+1$ ranks gives
\[
          |\F|\le (n+1)h(1+n u^{120})\le u^{130}.
\]
\end{proof}

Theorems~\ref{thm:stablecase} and~\ref{thm:cliquecase} now complete the proof of Theorem~\ref{thm:trace}.

\section{The trace bound for a longer arm}\label{sec:long}
In this section $R$ and $P$ are disjoint, $n=|P|$ and $h=h(G[R])$.
We allow arbitrary edges in $P$. The \emph{apex} of a bull is its
triangle vertex of degree two. We shall need three restrictions on
the neighborhood of a pin within an induced subgraph of $G[R]$.

\begin{theorem}\label{trace}
Suppose the net has the Erd\H{o}s--Hajnal property. There is an
absolute $d$ such that the number of distinct traces of $R$ on $P$
is at most $(n+h+2)^d$ if every pin has the following properties.
\begin{enumerate}
\item On an induced $P_4$ of rows, its neighbors are never exactly
the two middle vertices.
\item On an induced bull of rows, its neighbors never consist of
the apex alone.
\item On an induced net of rows, its neighbors never consist of
a single leaf.
\end{enumerate}
\end{theorem}

\begin{lemma}\label{long}
For $k\ge2$ the hypotheses on $G,R,P$ in Theorem~\ref{local}
imply conditions 1--3 of Theorem~\ref{trace}. In fact, the path
ending at $r_{k-1}$ suffices.
\end{lemma}
\begin{proof}
Write $p$ for the pin. In case 1, on a path $a,b,c,f$ the triangle
is $b,c,p$, the short arms are $b,a$ and $c,f$, and the long arm
is $p,e,r_1,\ldots,r_{k-1}$. In case 2 retain the triangle and the two
short arms of the bull and use $v,p,e,r_1,\ldots,r_{k-2}$ at its apex $v$.
In case 3 let $a$ be the leaf adjacent to $p$ and $v$ its corner.
Keep the original triangle and the two other short arms and use
$v,a,p$ followed by the first $k-2$ vertices of $e,r_1,\ldots$.
For $k=2$ this last arm ends at $p$. In every case the rows induce the
specified graph, $p$ has exactly the indicated row neighbors, $e$
has no row neighbors, and no $r_i$ has a neighbor among the rows or
pins. The path itself is induced. These facts exclude every extra
edge, giving an induced $N_k$.
\end{proof}

We first isolate the small configuration that will arise when we compare
three nets. We then show how to make the adjacencies between two lists
of rows uniform on either side of the diagonal. These ingredients will
let us compare nets without assuming that their vertex sets are disjoint.

\subsection{Three copies of a net}
Write $F$ for a net whose triangle has vertices $A,B,C$ and whose
respective leaves are $a,b,c$. We call these six positions \emph{roles}.
Let $\Delta$ be a nonempty set of nonedges of $F$ and let $D$ be the
set of their endpoints. Take a copy of $F$ with subscript $0$ and
two copies of $F[D]$ with subscripts $1,2$. Write $X_i$ for the
vertex of role $X$ in copy $i$. For $X\notin D$, use $X_i=X_0$ for
all $i$. Define the remaining edges by the following rules.
\begin{itemize}
\item For $X\ne Y$, $X_iY_j$ is an edge precisely if
$XY\in E(F)$ or both $i\ne j$ and $XY\in\Delta$.
\item For $X\in D$ the only edge among $X_0,X_1,X_2$ is $X_1X_2$.
\end{itemize}
Let $S$ be a nonempty subset of $D$ containing no pair in $\Delta$.
Call the vertices $X_1$ with $X\in S$ positive and all other vertices
negative. A positive role is a member of $S$.

\begin{lemma}\label{finite}
This graph contains an induced four-vertex path with just its middle
vertices positive, or an induced bull with just its apex positive.
\end{lemma}
\begin{proof}
We give all witnesses up to simultaneous permutations of the three
corners and their leaves. We write $(u,v,w,x)$ for a path in order
and $[u,v,w\,|\,x,y]$ for a bull with triangle $u,v,w$, apex $u$
and leaves $x,y$ at $v,w$, respectively. Thus in the latter notation
the edge set must be exactly $\{uv,uw,vw,vx,wy\}$. The two adjacency
rules above determine each of the following witnesses.

\paragraph{At least two positive corners.}
Take $A,B$ positive. If all corners are positive, at most one leaf
is positive. Indeed, two positive leaves would leave the third corner
incident with no pair of $\Delta$, contrary to membership in $D$.
In this case choose $A,B$ with their leaves negative.
If $a,b$ are both negative, use $(a_1,A_1,B_1,b_1)$.
If both are positive, $aB,Ab\notin\Delta$, so use
$(a_0,A_1,B_1,b_0)$.

Otherwise take $a$ positive and $b$ negative. Then $aB\notin\Delta$
and $Bc\in\Delta$ since $B\in D$. If $ab\notin\Delta$, use
$(a_0,A_1,B_1,b_1)$. For $ab\in\Delta$ the witnesses are
\[
\begin{array}{c|l}
 ac\in\Delta &[B_1,c_0,C_2\,|\,a_2,B_0]\\
 ac\notin\Delta &[B_1,b_1,B_2\,|\,a_2,c_1].
\end{array}
\]
For example, in the first line $B_1c_0$ and $c_0a_2$ are supplied
by $Bc,ca\in\Delta$. The edges $B_1C_2,c_0C_2,C_2B_0$ come from
$F$. The pairs $B_1B_0,c_0B_0,C_2a_2$ are nonedges by the subscript
rules, and $aB\notin\Delta$ excludes $a_2B_0,a_2B_1$.
In the second line $c$ is negative because $Bc\in\Delta$.

\paragraph{Just one positive corner.}
Let it be $A$. If $b,c$ are negative, use
$[A_1,B_1,C_1\,|\,b_1,c_1]$. Otherwise take $b$ positive.
Now $Ab\notin\Delta$, so $Ac\in\Delta$ and $c$ is negative.
If $bc\in\Delta$ use $[A_1,C_2,c_0\,|\,A_0,b_2]$.
If $bc\notin\Delta$ use $[A_1,C_0,B_1\,|\,c_1,b_0]$.

\paragraph{No positive corner.}
Choose a positive leaf $a$. If $aB\in\Delta$ and $ab\notin\Delta$,
use $[a_1,A_0,B_0\,|\,a_0,b_0]$. Interchanging $(B,b)$ and $(C,c)$
as needed, we may therefore assume
\[
 aB\in\Delta\ \Longrightarrow\ ab\in\Delta,\qquad
 aC\in\Delta\ \Longrightarrow\ ac\in\Delta.
\]
Since $a\in D$, we may take $ab\in\Delta$, so $b$ is negative.
If $aC\notin\Delta$, use $[a_1,a_2,b_0\,|\,b_1,C_1]$ when
$bC\in\Delta$ and $[a_1,a_2,A_1\,|\,b_1,C_0]$ otherwise.
Thus we can assume $aC\in\Delta$, giving $ac\in\Delta$ and $c$
negative. Applying the same argument with $b,c$ exchanged leaves
$aB\in\Delta$ as well. If $cB\in\Delta$ use
$[a_1,B_0,A_1\,|\,c_1,B_1]$, and use the symmetric choice for
$bC\in\Delta$. In the remaining case use
$[a_1,B_0,C_0\,|\,b_1,c_1]$.
\end{proof}

\subsection{Two lists of rows}
For an ordered square matrix the two strict triangles are the sets
of entries strictly above and strictly below the diagonal.
\begin{lemma}\label{twolist}
Let $(a_i)_{i=1}^m,(b_i)_{i=1}^m$ be disjoint lists of distinct
vertices, with $a_i b_i$ having a constant edge bit. Suppose each
crossing matching on two vertices of each list forces equality of
the two within-list edge bits. Suppose the first list has distinct
words on $n\ge1$ pins satisfying condition~1 of Theorem~\ref{trace}
and that its largest homogeneous set has size at most $h$. There is a set of labels of
size at least $m^{1/16}/(12L)$, where $L=(4h+2)nh^2$, on which each
strict triangle of the matrix $(\mathbf 1_{a_i b_j\in E(G)})$ is constant.
\end{lemma}
\begin{proof}
Use as profiles the neighborhoods of rows in the entire second list.
If one profile occurs on at least $\sqrt m$ labels, their matrix is
constant by its diagonal. Otherwise take one row per profile. Their
inclusion order has a chain or antichain of size at least $m^{1/4}$,
since a poset of height $p$ and width $q$ has at most $pq$ elements.

On a chain complement the entries if necessary to have diagonal zero,
and order its $l$ rows by increasing inclusion. On their paired columns
the $j$th column switches from zero to one at a threshold $t_j>j$,
with $l+1$ allowed. The intervals $[j,t_j-1]$ have either a subfamily
of size at least $\sqrt l$ meeting at one point, or that many pairwise
disjoint members, by greedy interval coloring. A common point gives a
constant zero matrix. Disjoint intervals give constant upper and lower
triangles in chain order. By the Erd\H{o}s--Szekeres theorem~\cite{es},
some subsequence of these labels is monotone in the original order
and has length at least the square root of their number. This gives
the required bound upon restoring the entries.

On an antichain Lemma~\ref{lem:transversal} gives an induced transversal on the first list of order
at least $m^{1/4}/L$, prime whenever its order exceeds three. If
this lower bound is at most three, a single label suffices. Otherwise
the profiles on the full second list remain incomparable. Lemma~\ref{lem:prime} applies. Its hypothesis is
that rows using any two columns oppositely have a constant between-row
edge bit, provided here by the checkerboard identity. Consequently the
profiles or their complements form a sunflower. Each column is thus
constant zero, constant one, or has one exception to a common baseline
bit. Keep the most frequent of these three types among the paired
columns, first retaining their labels. For exceptional columns draw an
arc from each index to the exceptional row's index when it is different
and still present. Every induced subgraph of the resulting undirected
graph has at most as many edges as vertices, so it is 3-colorable.
Its largest color class has constant off-diagonal entries. These losses
give at least $m^{1/4}/(9L)$ labels, as required.
\end{proof}

\subsection{Counting common omissions}
\begin{proof}[Proof of Theorem~\ref{trace}]
We may assume $n,h\ge1$. Put $U=n+h+2$ and write $M_v=P\setminus N_G(v)$.
Keep one row per word and partition by $|M_a|$ into at most $n+1$
ranks. In one rank each induced net $S$ has color
$K(S)=\bigcap_{v\in S}M_v$. If $J$ colors occur and $\epsilon$
is an Erd\H{o}s--Hajnal exponent for the net, the rank has size at most
\[
                      h^{1/\epsilon}(1+nJ).
\]
Indeed the rows in no net induce no net. For every other row assign
an inclusion-maximal color of an incident net and an omitted pin
outside that color. The pin exists since all six omission sets are
distinct with the same cardinality. Rows assigned the same pair
induce no net, since its intersection would strictly contain their
assigned maximal color.

\paragraph{Choosing and comparing nets.}
If $J=0$ we are done. Choose one labeled copy of $F$ for each
color, so each copy is a list of six rows, one in each role. We call such a list a record
and index the records in an arbitrary order.
We restrict the list of copies several times, always keeping distinct
colors. We account for the losses at the end.

First arrange that some roles are fixed and the remaining tuples
are mutually vertex-disjoint. At a stage with $m$ records, if a
variable role takes a single value more than $\sqrt m$ times,
fix that role-value and retain its records. Otherwise any one
vertex occurs in at most $6\sqrt m$ records in any variable
position. Greedily take records disjoint on their variable
vertices, keeping at least $\sqrt m/36$. At most six role
fixings are needed. Distinct roles within any net contain distinct
rows, so a variable role cannot coincide with any fixed one.
For each pair of different roles choose two opposite witnesses
among the full original pins. This is possible by equal rank and
distinctness. Retain common choices throughout all records at a
cost of at most $n^{30}$, allowing the bounded small cases directly.

For two variable roles $u,v$ consider their indexed row lists.
Whenever a two-by-two crossing matrix is a matching, the two
internal bits agree, because otherwise a common witness pin is adjacent to just
the middles of the resulting four-vertex path. The diagonal
crossing bit is fixed as $F_{uv}$, the adjacency bit of $u,v$ in $F$. Lemma~\ref{twolist} retains at least
$m^{1/16}/(12(4h+2)nh^2)$ records on which each strict triangle
of the crossing matrix is constant. Use it successively for all
pairs of variable roles while retaining the induced index order.
With a fixed role, the entire crossing matrix already has its
original $F$-bit.

If only one record remains we stop. Otherwise, if the two triangular
bits of a variable pair disagree, we show that the number of records
is polynomially bounded in $h$. Orient the order so
that the neighbors of each row of the first role form an initial segment of the
second role's list. In the second list there cannot be an ordered
four-vertex graph with edges $12,14,23$. Given one, take a row of
the first role adjacent to exactly the first two of these four, using
the second index for diagonal bit one and the third for diagonal bit zero.
This row becomes the apex of a bull with the four second-role
rows, and a witness pin is adjacent to exactly this apex, contrary to
condition 2. The displayed ordered pattern and its ordered
complement both belong to the class of ordered graphs constructed
from singletons by successively adding a vertex of degree at most
one at either end of the order. Indeed,
in the pattern delete the rightmost vertex then the leftmost, and
in its complement delete the leftmost vertex twice, each deletion
being of degree at most one. By the ordered theorem of Nguyen,
Scott and Seymour~\cite[Theorem~1.11]{ordered}, exclusion of
this pattern implies a homogeneous set of size at least a fixed
power of the length of the list. More explicitly, their theorem applies when
$H_1,\overline{H_2}$ belong to their class and the ordered host
excludes $H_1,H_2$. Take $H_1=H_2$ equal to our ordered pattern.

It remains that the two triangular bits agree on each pair.
Write $C_{uv}$ for their common value, making a graph $C$ on the
six roles. For a fixed role, set $C_{uv}=F_{uv}$ on its incident
pairs. If $F_{uv}\ne C_{uv}$, both roles are variable and have
the same within-role graph on the indices. Indeed, for any two labels the
four crossing entries give a matching, so the checkerboard identity
applies. If $F_{uv}=1,C_{uv}=0$, the crossing graph itself is
a matching. The common within-role graph is bull-free, since a
bull in role $v$ with apex of index $i$ gets the row of role $u$
at $i$ as its sixth net vertex, a leaf. A witness pin complete to the $u$-list
and anticomplete to the $v$-list is adjacent only to this leaf on that net, contrary to
condition 3. The Erd\H{o}s--Hajnal property of the bull~\cite{bull} gives a polynomial
bound on the index size in this case.

\paragraph{Components of the added edges.}
We can therefore assume $F\subseteq C$ and put
$\Delta=E(C)\setminus E(F)$. Different components of the graph
$(V(F),\Delta)$ have all prescribed cross adjacencies exactly
as in $F$, for arbitrary choices of indices. Within a nonsingleton
component $D$ every role has the same index graph $Q$, by the
checkerboard identity along its edges. Its largest homogeneous set has size at
most $h$.

Keep only the pins $X$ jointly omitted by at least one of the
retained sextuples. All removed pins are absent from every
retained color. For a component $D$ and label $i$ write
$K_D(i)$ for the pins of $X$ missed by all its $D$-rows.
It is enough to bound the number of possible $K_D(i)$ in each of
the at most six components, since the color $K(i)$ of record $i$
is $\bigcap_D K_D(i)$.
For any $x\in X$ we can use one retained copy all of whose rows are nonadjacent to $x$
to fill every role outside $D$. Its choices can be made separately
for each $x$ and are compatible with all choices inside $D$,
including when an index coincides. If $D$ is a singleton and
some $D$-row is adjacent to $x$, take it along with those
other roles to obtain a net on which $x$ has a single neighbor.
If that vertex is a leaf, use condition 3. If it is on the
triangle, delete its own leaf and use condition 2.
Thus a singleton has constant projection.

Fix a nonsingleton component $D$ and choose one label for each
distinct $K_D(i)$, keeping the original copies avoiding each pin for
use outside $D$. Write $(i,u)$ for the row in role $u$ of record $i$
and $\Delta[D]$ for the edges of $\Delta$ in $D$. For $x\in X$ call
a label $i$ negative if $x\in K_D(i)$ and positive otherwise.
Mark the ordered pair $i,j$ of nonadjacent $Q$-labels
if for some $x\in K_D(i)$ and some edge $uv$ of $\Delta$ within $D$ the roles
$u,v$ at $j$ are both adjacent to $x$. For fixed $i,x,uv$ there is at most
one such $j$. Indeed, two choices $j,j'$ would give the path
\[
             (i,u),(j,v),(j',u),(i,v)
\]
on which $x$ is adjacent to just the middles. Indeed $uv$ is a nonedge
of $F$ and an edge of $C$, while $ij,ij'$ are $Q$-nonedges.
The directed marked graph has outdegree at most $n|\Delta[D]|$.
Its underlying graph is $(2n|\Delta[D]|+1)$-colorable, by
the average degree bound on every induced subgraph. Keep a
largest independent color class.

Fix $x\in X$. For any negative $i$ the roles adjacent to $x$ at a positive $Q$-nonneighbor
$j$ now form a nonempty $\Delta[D]$-independent set. There can
be no other negative $Q$-nonneighbor $l$ of $i$ adjacent to $j$
in $Q$. If there were one, take $i,j,l$ as records $0,1,2$
and fill the roles outside $D$ from the original copy avoiding $x$. This is exactly
Lemma~\ref{finite}, including the
within-role bits $0,0,1$ on the three label pairs. Its path
violates condition 1 or its bull violates condition 2.

For each $x$, therefore, every positive label has the same
adjacency to the two ends of any $Q$-nonedge between negative
labels. Every connected component of the complement of the graph
on the negatives is a module of $Q$. Each positive label is uniform on it
by propagation along those nonedges, and other negatives are
complete to it. The assertion persists in every induced restriction,
using the components there.

Write $M$ for the number of labels left in the color class. Use
any role of $D$ as an actual copy of $Q$ on $M$ rows with
distinct \emph{original full words}. Its original pins satisfy
the middle-vertex condition. Lemma~\ref{lem:transversal} gives a transversal of order
at least $M/((4h+2)nh^2)$ (trivially if $M=1$), prime if of order greater than three.
On that prime induced graph the negatives of every varying
$x\in X$ form a clique. Each component of their complement
is a proper module and hence a singleton. So at most $h$ labels
omit each varying pin in the component projection. Only one
label can omit no varying pin, since the retained $K_D(i)$ were
chosen distinct. There are at most $nh+1$ transversal labels
in the prime case. Combining this with the small case gives
\[
                M\le(4h+2)nh^2\max(3,nh+1).
\]

\paragraph{Accounting for the losses.}
Write $\delta,\rho>0$ for the exponents of the bull~\cite{bull} and
of the ordered pattern used above, respectively. For a nonsingleton
component, restoring the discarded color classes gives at most
\[
 (18n+1)(4h+2)nh^2\max\{3,nh+1\}\le U^{11}
\]
distinct projections, since $\Delta$ has at most nine edges.
The product over components bounds the final number of copies
by $U^{66}$. Taking account of the two possible earlier stops,
the bound is $U^T$ where $T=\max\{66,1/\delta,1/\rho\}$.

If the number after an application of Lemma~\ref{twolist} is at most
$U^b$, then the number before it was at most $U^{16(b+8)}$, since
$12L=12(4h+2)nh^2\le U^8$. There were at most fifteen such applications.
Their inversion gives exponent at most $16^{15}(T+9)$.
The common pins cost at most another $30$ in the exponent.
Each of at most seven earlier selections kept at least $\sqrt m/36$
of $m$ copies, so reversing it replaces $b$ by at most $2(b+3)$.
Consequently
\[
 J\le U^{128(36+16^{15}(T+9))}.
\]
Summing the first bound of this proof over the $n+1$ ranks shows that
$d=2+1/\epsilon+128(36+16^{15}(T+9))$ suffices. All three exponents
$\epsilon,\delta,\rho$ are absolute.
\end{proof}

\section{Combs and approximation by blocks}\label{sec:comb}
We now give the induction step that uses the local estimates.
Fix $k\ge1$, and write $H=N_k$ and $F=N_{k-1}$. Denote by $v_*$ the
vertex of $F$ to which a leaf is added to obtain $H$.
Throughout this section and the next we assume that $F$ has the
Erd\H{o}s--Hajnal property and that the conclusion of
Theorem~\ref{local} holds for this particular $k$ with some fixed
exponent. We work in an $H$-free graph $G$ and put $J=\overline G$.

The edge density of nonempty disjoint sets $X,Y$ is the number of
edges between them divided by $|X||Y|$. A \emph{blockade} is a
sequence of disjoint nonempty sets called blocks. Its length is
the number of blocks and its width is their minimum size. A
$(T,w)$-blockade has length at least $T$ and width at least $w$.
We allow real lower bounds for sizes. A blockade is \emph{pure}
if each pair of blocks is complete or anticomplete. We say it has
\emph{error at most $z$} if each pair has edge density at most $z$
or at least $1-z$. This condition is invariant under complementation.
For the final step we need a stronger asymmetric condition. A blockade is
\emph{semisparse at $z$} in a specified graph if each pair of its
blocks is complete or has edge density at most $z$ in that graph.

A graph $L$ is $\theta$-\emph{sparse} if its maximum degree is at most
$\theta |L|$, and $\theta$-\emph{restricted} if $L$ or its complement
is $\theta$-sparse. We apply these terms to sets when the induced
subgraphs have the specified property.

R\"odl~\cite{rodl} proved that for every fixed $F$ and $\eps>0$,
every $F$-free graph has an $\eps$-restricted set of linear size.
Nikiforov~\cite{nik} allowed a small proportion of induced copies of
$F$. Fox and Sudakov~\cite[Conjecture~7.1]{fs} asked for polynomial
dependence on $\eps$ in the edge-density version of R\"odl's theorem.
Fox, Nguyen, Scott and Seymour~\cite{fnss} introduced the corresponding
property for graphs with few copies. We use the following form of the polynomial Nikiforov
theorem of Buci\'c, Fox and Pham~\cite[Theorem~4]{bfp},
see also~\cite[Theorem~2.5]{nguyenpaths}.
A labeled copy means an induced embedding.
\begin{theorem}\label{viral}
If a fixed graph $F$ has the Erd\H{o}s--Hajnal property, there is
$b_0\ge2$ such that for $0<\eps\le1/2$ every graph of order $n\ge1$
either has an $\eps$-restricted set of size at least $\eps^{b_0}n$
or has at least $\eps^{b_0} n^{|F|}$ labeled copies of $F$.
\end{theorem}
Indeed, in the formulation of~\cite{nguyenpaths} with exponent $d$,
the copy threshold is $(\eps^d n)^{|F|}$ and the size guarantee is
$\eps^dn$, so $b_0=d|F|$ suffices.

\subsection{The two orientations}
A comb of length $K$ and width $W$ has disjoint nonempty sets
$B_1,\ldots,B_K$ of size at least $W$, called \emph{teeth}, and
distinct vertices $e_1,\ldots,e_K$ outside them, called \emph{handles}.
A \emph{positive} comb has $e_i$ complete to $B_i$ and anticomplete
to $B_j$ for $j\ne i$. A \emph{negative} comb has the reverse
relations. These signs always refer to $G$. The handles need not form
a homogeneous set. In a rooted comb of either sign, an additional
vertex $r$ is complete to the handles and anticomplete to the teeth.
The comb has \emph{depth at least $d$} if there is an induced path
$r,s_1,\ldots,s_d$ disjoint from the handles and teeth, with
$s_1,\ldots,s_d$ anticomplete to all handles and teeth.
We may truncate this path at any time.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.92cm,y=.8cm,point/.style={circle,fill=black,inner sep=1.8pt},tooth/.style={draw,rounded corners=3pt,fill=white,minimum width=8mm,minimum height=5mm,font=\small}]
\foreach \offset/\bit in {0/0,5.8/1}{
\begin{scope}[xshift=\offset cm]
\node[point,label=left:$r$] (r) at (0,0) {};
\node[point,label=above:$e_1$] (e1) at (1.5,.62) {};
\node[point,label=below:$e_2$] (e2) at (1.5,-.62) {};
\node[tooth] (a1) at (3.4,.62) {$B_1$};
\node[tooth] (a2) at (3.4,-.62) {$B_2$};
\ifnum\bit=0
\draw (r)--(a1) (r)--(a2) (e1)--(a1) (e2)--(a2);
\node at (1.65,-1.65) {$J$};
\else
\draw (r)--(e1) (r)--(e2) (e1)--(a2) (e2)--(a1);
\node at (1.65,-1.65) {$G=\overline J$};
\fi
\end{scope}}
\end{tikzpicture}
\caption{The same comb in $J$ (left) and in $G$ (right), where it is negative. A line
ending at a tooth denotes adjacency to every vertex in it. Only the prescribed
root--handle, root--tooth, and handle--tooth relations are illustrated.}
\label{fig:comb}
\end{figure}

In a negative comb of depth at least $k-1$, the path
$e_i,r,s_1,\ldots,s_{k-1}$ has $k$ edges. With $R\subseteq B_i$ and
$P\subseteq\bigcup_{j\ne i}B_j$, it satisfies \emph{all} the hypotheses
of Theorem~\ref{local}. Both signs have a further useful property.

\begin{lemma}\label{deepcheck}
In a comb of either sign and depth at least $k-1$, each pair of
different teeth satisfies the checkerboard identity.
\end{lemma}
\begin{proof}
Suppose the cross edges are $ac,bd$ with $a,b$ in one tooth
and $c,d$ in another, where $ab$ is an edge and $cd$ is not.
For a positive comb take the handle $e$ of the first tooth, and for
a negative comb take that of the second. In either case $e$ is
adjacent to $a,b$ and nonadjacent to $c,d$. The triangle $a,b,e$
has arms $a,c$ and $b,d$ and $e,r,s_1,\ldots,s_{k-1}$.
There are no other edges by the cross matching, the nonedge $cd$
and the root path conditions. This gives $H$, a contradiction.
\end{proof}

\subsection{Approximating the teeth of a negative comb}
We group vertices with similar neighborhoods, as in the work of
Fox, Pach and Suk~\cite[Section~2]{fps} on graphs of bounded
VC-dimension. Here a large collection of well-separated neighborhoods
forces a large homogeneous set of rows. We use this alternative to
find a restricted subgraph when the grouping fails.

For the remainder of this subsection suppose that the comb is negative
and has depth at least $k-1$. Write $T$ for the number of teeth.
Theorem~\ref{local} gives constants $u,v>0$ with the following
property. After trimming the teeth to equal size, fix one tooth $A$ and
give the union of the other teeth the uniform probability measure $\mu$.
The trace distance of two rows is the measure of the symmetric difference of their traces.
Write $P_a$ for the trace of a row $a\in A$ on that union. For all
sufficiently large integers $m$,
\begin{equation}\label{eq:global-packing-property}
 \left.
 \begin{gathered}
 |S|=m,\quad S\subseteq A,\\
 \mu(P_a\mathbin{\triangle}P_b)>m^{-u}
       \quad(a,b\in S,\ a\ne b)
 \end{gathered}
 \right\}
 \quad\Longrightarrow\quad
 \max\{\alpha(G[S]),\omega(G[S])\}\ge m^v .
\end{equation}
To prove this, let $D$ be the exponent of Theorem~\ref{local} and take $u=v=1/(8D)$. Sample
$N=\lceil3m^u\log m\rceil$ pins independently from $\mu$. The probability that a given pair
of rows is not distinguished is at most $(1-m^{-u})^N\le m^{-3}$. With positive probability
all $m$ rows have distinct traces. Discard repeated pins. For large $m$, $N\le m^{2u}$. If
$h(G[S])<m^v$, Theorem~\ref{local} gives
\[
       m\le (N+h(G[S])+2)^D
       \le (3m^{2u})^D=3^D m^{1/4}<m,
\]
a contradiction. The sampling proof works for any probability measure on the exterior pins.

The diameter of a set of rows is its greatest pairwise trace distance. We call a selected
set of rows in one tooth a \emph{cell}. An \emph{edge sign} for a pair of parts predicts
that its vertex pairs are edges, and a \emph{nonedge sign} predicts nonedges. Its
\emph{disagreement density} is the fraction of vertex pairs for which the prediction fails.
We also call the two signs dense and sparse, respectively.

\begin{lemma}\label{lem:global-cells}
Let the $T$ teeth have size $w$. For all sufficiently large $m$, either
some tooth contains an $m^{-v/2}$-restricted induced subgraph of size
at least $w/(2m^2)$, or every tooth has disjoint cells covering at least
half its vertices, each of size at least $w/(8m^2)$ and trace diameter
at most $2m^{-u}$. In the second case one can take an equal-sized part
of size at least $w/(8m^2)$ in one cell of each tooth and assign an
edge or nonedge sign to each pair of parts so that every disagreement density
is at most $8T^2m^{-u}$.
\end{lemma}
\begin{proof}
Fix a nonempty residual set $Z$ in one tooth, set $\theta=m^{-v/2}$,
$r=\lfloor m^v\rfloor$, and sample $m$ vertices independently and
uniformly from $Z$. Unless some closed ball of radius $m^{-u}$ about
a member of $Z$ contains at least $|Z|/(4m^2)$ members, the probability
of any pair at distance at most $m^{-u}$ is at most
$\binom m2/(4m^2)<1/8$. A separated sample consists of distinct vertices
and contains a stable set or clique of $r$ vertices by
\eqref{eq:global-packing-property}.

Suppose $Z$ has no $\theta$-restricted induced subgraph of size
at least $|Z|/m^2$. We use the Kleitman--Winston method~\cite{kw}
to bound the probability of such a separated, homogeneous subsample
(see also~\cite[Lemma~12]{bfp}). Treat a stable set $I$ of $r$ distinct sampled
vertices first, fixing tie breaks on $Z$. Starting with $Z$, process
a maximum-degree vertex $z$ of the current induced subgraph while
its order is at least $|Z|/m^2$. If $z\notin I$, delete $z$.
If $z\in I$, record its sample position and delete its closed
neighborhood. A record removes more than a $\theta$ fraction, so
the number $j$ of records is at most
$b=\lceil 2\log(m)/\theta\rceil+1$. Given the ordered record positions
and their values, we can reconstruct the final residual by running the same scan,
treating exactly the recorded vertices as members. All the other
$r-j$ chosen positions must land in this residual of relative size
less than $m^{-2}$. For each $j$ there are at most $m^j m^{r-j}$
choices of the ordered records and the other positions. Conditional on
the recorded values, those other positions still have independent uniform
values when estimating the probability that they lie in the reconstructed
residual. The same count in $\overline G$ handles cliques. The union
bound is at most $2(b+1)m^{2b-r}<1/2$ for large $m$, contradicting
the separated-sample probability. Thus either the ball exists or the
restricted subgraph does.

Remove such a ball intersected with $Z$ as a cell, repeating until
half the tooth is covered. At every step $|Z|>w/2$, which gives the
claimed sizes and diameter. If all teeth yield cells, select a cell
in each tooth with probability proportional to its size, independently
between teeth. In each cell choose a uniform representative and an
independent uniform test vertex. Color a tooth pair by the adjacency
of its representatives. Marginally each vertex of a fixed tooth has
probability at most $2/w$ as representative or test vertex.
For a uniformly random ordered pair of distinct teeth, replace its
first representative by its test vertex. Conditional on that tooth and
its two vertices, the changed trace has symmetric-difference measure
at most $2m^{-u}$. The other tooth is uniform and each of its vertices
has marginal probability at most $2/w$, so the probability of changing
the sign is at most $4m^{-u}$. The same bound holds for the second
replacement by independence between teeth. The expected sum of cell-pair
disagreement densities is therefore at most $8\binom T2 m^{-u}$.
Conditional on the cells and signs, uniform independent subsampling
of each cell to the common minimum size preserves each expected density.
Some choice has sum at most $8T^2m^{-u}$, which bounds every term.
\end{proof}

\subsection{Improving the error on a pair}
The next lemma applies even when the two sides have very different
sizes. The normalization in its first conclusion lets us use the
lemma on many pairs simultaneously.
\begin{lemma}\label{peel}
Consider a bipartite graph with $m\ge1$ rows and $n\ge1$ columns
of density at most $q_0$, where $0<q_0\le2^{-40}$.
For $0<\xi\le1/4$, at least one of the following holds.
\begin{enumerate}
\item Deleting a fraction at most $2q_0^{1/8}$ on each side
leaves at most $\xi mn/4$ edges and hence density at most $\xi$.
\item Some $j$ distinct rows each have at least $n/j^{13}$
neighbors adjacent to none of the other chosen rows, where
\[
          \tfrac12 q_0^{-1/4}\le j\le(4/\xi)^{1/4}.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
At any stage let $q$ denote the surviving edge count divided by the
\emph{original} $mn$. If $q\le\xi/4$, stop. Otherwise put
$j=\lfloor q^{-1/4}\rfloor$. Remove columns whose current
degree exceeds $q^{1/2}m$, losing at most $q^{1/2}n$ columns.
Among the surviving rows take the set $S$ of rows now having at
least $q^2n$ surviving neighbors. If $|S|<q^{1/8}m$, delete $S$
and repeat. The new normalized count is at most $q^2$.
Thus in these rounds the fraction deleted on each side
is at most
\[
 \sum_{i\ge0}q_0^{2^i/8}\le 2q_0^{1/8}.
\]
If only these rounds occur, the normalized count eventually falls
below $\xi/4$. The surviving sides have at least half their
original sizes, making their actual density at most $\xi$.

If instead $|S|\ge q^{1/8}m$, some edge survives the deletion
of columns, since every row in $S$ has positive degree. Its column
has degree at most $q^{1/2}m$, so $m\ge q^{-1/2}$. Hence
$|S|\ge q^{-3/8}\ge 2j$.
Choose $2j$ distinct rows uniformly in $S$.
Conditional on selecting a row, each remaining neighbor of that
row has probability at most
\[
    (2j-1)\frac{q^{1/2}m}{|S|-1}\le4q^{1/8}
\]
of also being adjacent to another selected row. By Markov's
inequality the conditional chance of losing more than half
its neighbors is at most $8q^{1/8}<1/2$. Some choice has at
least $j$ rows retaining at least $q^2n/2$ private neighbors
each. Their private sets are pairwise disjoint. Since
$q>(j+1)^{-4}$, we have $q^2n/2\ge n/(512j^8)\ge n/j^{13}$ for all $j\ge 32$. Finally
$q_0\ge q>\xi/4$ and $j=\lfloor q^{-1/4}\rfloor$
give the claimed two bounds on $j$.
\end{proof}

\begin{corollary}\label{simultaneous}
Let $t\ge4$ parts of common size $V$ lie in different teeth of
a rooted comb of depth at least $d$. Suppose they have error at most
$(64t)^{-16}$. For $0<z\le1/4$, either we can retain at least half
of each part with error at most $z$, or there is a comb on two parts
with $t\le j\le z^{-2}$ handles in the first and teeth of width at
least $V/j^{13}$ in the second. If the old comb is positive, the
new comb has depth at least $d+1$. If $d\ge k-1$, its teeth form a
pure blockade for either sign of the old comb.
\end{corollary}
\begin{proof}
On each pair apply Lemma~\ref{peel} to the edges or nonedges,
whichever have smaller density, with $q_0=(64t)^{-16}$ and $\xi=z$.
If the first conclusion always holds, take the union of deletions in
each part. Their cost is at most $2tq_0^{1/8}V<V/2$ and at most
$zV^2/4$ errors remain per pair. Otherwise the selected rows and
their private sets give a positive comb for edges or a negative comb
for nonedges. The stated bounds on $j$ follow from the lemma.
For an old positive comb the handle of the first part's tooth is a
new root, with the old root and its path following it. For $d\ge k-1$
choose any two new handles and one vertex in each corresponding new
tooth. The cross edges between the two pairs form a matching in $G$
in either sign. Lemma~\ref{deepcheck} makes the adjacency between
the two chosen tooth vertices equal to the adjacency of their
handles, independently of the choices.
\end{proof}

\subsection{Approximating the teeth of a positive comb}
\begin{lemma}\label{rainbow}
There are $a>0$ and $b>0$ such that in every positive comb of
sufficiently large length $K$ and width $W$ we can choose $t\ge K^a$
distinct teeth and a part of common size at least $W/K^b$ in each
with error at most $(64t)^{-16}$.
\end{lemma}
\begin{proof}
Trim the $q=K$ teeth to equal size and denote their union by $U$.
Every induced copy of $F$ in $U$ uses some tooth twice. Otherwise
the handle of the tooth containing the image of $v_*$ is adjacent
to exactly that vertex of the copy. Adding this handle gives $H$.
Thus, with $f=|F|$, the union of the
teeth has at most $\binom f2|U|^f/q$ labeled copies of $F$, because
two specified labels land in the same tooth in a $1/q$ fraction of
all maps. Take $b_0$ from Theorem~\ref{viral} and set
$\eps=q^{-1/(4b_0+4)}$. For sufficiently large $q$ we have
$\binom f2/q<\eps^{b_0}$, so the theorem gives an $\eps$-restricted
$R\subseteq U$ with $|R|\ge\eps^{b_0}|U|$.
Keep the slices $R_i=R\cap B_i$ of size at least $|R|/(2q)$.
Their union $D$ has size at least $|R|/2$. Sample
$t=\lfloor\eps^{-1/64}\rfloor$ indices independently with
probabilities $|R_i|/|D|$. The probability of any repeat is
at most $2t^2/(q\eps^{b_0})=o(1)$. Let $L$ be whichever of $G,J$ is $\eps$-sparse on $R$. In $L$,
count a repeated index as contributing zero. The expected density
for two independently chosen slices is then at most
$\eps |R|/|D|\le2\eps$, by the maximum degree bound on $L[R]$.
Hence the expected sum of all these densities
is at most $t^2\eps$ and
$t^2\eps\cdot 2(64t)^{16}=o(1)$. Some $t$ distinct indices have
sum at most $(64t)^{-16}$. Uniformly subsample all their slices to
the common minimum size, preserving the expected sum, and choose an outcome with sum at most
$(64t)^{-16}$. This gives the result, since $t\ge K^{1/(512(b_0+1))}$ for large $K$
and the minimum size is at least $\eps^{b_0}W/2$.
\end{proof}

\section{Increasing the length of the root path}\label{sec:depth}
We continue with the assumptions of Section~\ref{sec:comb}. Our aim
is to make the pairwise error as small as we wish without paying
for its reciprocal in the width unless we also gain sufficiently
many blocks. The second possible outcome below carries its own
parameter $l$, which determines both the degree bound and the
guaranteed size.

\begin{proposition}\label{nested}
Fix $0\le d\le k-1$ and a sign. There exists $0<a\le1$ such that
for each $D\ge5$ there are $b\ge1$ and $K_1$ with the following
property. Let a rooted comb of the given sign have depth at least $d$,
length $K\ge K_1$ and width $W$. For every $0<z\le1/4$ there is an
integer $K^a\le l\le(K/z)^b$ such that the union of the teeth contains
\begin{enumerate}
\item a blockade of length $l$, width at least $W/l^b$ and error
at most $z$, or
\item an $l^{-D}$-restricted set of size at least $W/l^b$.
\end{enumerate}
For the negative sign we may take $a=1$.
\end{proposition}

The order of the quantifiers is important. To carry out a step at
depth $d$ we will have to ask for a very strong degree bound at
depth $d+1$, chosen using the lower exponent $a$ at that depth.

\subsection{Splitting one tooth}
Fix a negative comb of depth at least $d$, one of its teeth, its
handle $e$, and the set $P$ of all vertices of the other teeth.
A vertex $p\in P$ is \emph{balanced} on a nonempty subset $B$ of
the fixed tooth at tolerance $\lambda$ if both its neighbors and
its nonneighbors in $B$ number at least $\lambda |B|$.
Call $B$ \emph{uniform at $z$} if every $p\in P$ has at most
$z|B|$ neighbors or at most $z|B|$ nonneighbors there. The choice
can depend on $p$.

There are two ways to attach a longer root path. If new handles
belong to $P$ and their teeth lie in $B$, we use $e,r,s_1,\ldots,s_d$.
If the handles belong to $B\cap N_G(p)$ and their teeth lie in
$B\setminus N_G(p)$, we use $p,e,r,s_1,\ldots,s_d$. In both cases
the first vertex is complete to the new handles and anticomplete
to the new teeth. All later vertices are anticomplete to the new
handles and teeth, and the path is induced by the original comb
relations. These assertions hold for either sign of the new comb.

\begin{lemma}\label{cover}
Let $0<\lambda<1/1600$, $0<z\le1/4$. If no $p\in P$ is balanced
on $B$ at tolerance $\lambda$, then either a subset of size at least
$|B|/2$ is uniform at $z$, or there is a comb of either sign of depth
at least $d+1$ with teeth in $B$, of length and width satisfying
\[
         (4\lambda)^{-1/2}\le j\le 4/z,\qquad
         W'\ge |B|/(4j^2).
\]
\end{lemma}
\begin{proof}
Assign each pin to the graph $G$ or $J$ in which it has fewer than
$\lambda |B|$ neighbors in $B$. In each graph separately, choose
assigned pins greedily while a pin adds at least $z|B|/4$ new
neighbors to the current union. At most $4/z$ pins are chosen in
either graph. If both unions have size at most $|B|/4$, the
complement of their union in $B$ is uniform at $z$ by the stopping
rule.

Otherwise let $Z$ be a union of size greater than $|B|/4$ in one
graph. We use the comb lemma of Chudnovsky, Scott, Seymour and
Spirkl~\cite[2.1]{fivehole}, which develops an argument of
Tomon~\cite{tomon} and Pach and Tomon~\cite{pt}. Apply it to the
bipartite graph of edges between the chosen pins and $Z$ with
$d=1/2$ and $\Gamma=|Z|$, as in~\cite[Lemma~2.2]{nguyenpaths}.
It says that if every vertex of $Z$ is
covered by the pins and each pin has at most $\Delta$ neighbors
in $Z$, then either $|Z|\le20\sqrt{|Z|\Delta}$, or some $j$ pins
have at least $|Z|/j^2$ private neighbors each in $Z$.
Here $\Delta=\lambda|B|$ and $|Z|>400\Delta$, excluding the
first possibility. Since $|Z|/j^2\le\Delta$, the stated lower bound
on $j$ follows. The first attachment described above gives the path.
\end{proof}

\begin{lemma}\label{generic}
For any fixed integer $K_0\ge4$ there are constants $c>0$ and
$b_1\ge1$ such that for every nonempty $B$ as above and $0<z\le1/4$
at least one of the following holds.
\begin{enumerate}
\item A subset of size at least $|B|/2$ is uniform at $z$.
\item There are two disjoint parts of $B$, each of size at least
$c|B|$, with error at most $z$.
\item There is a comb of either sign of depth at least $d+1$, with
all teeth in $B$, length $K_0\le j\le z^{-b_1}$ and width at least
$|B|/j^{b_1}$.
\end{enumerate}
\end{lemma}
\begin{proof}
Choose $\lambda<\min\{1/1600,1/(4K_0^2)\}$ and
$0<\tau\le2^{-40}$ with $\tau^{-1/4}/2\ge K_0$. If no pin is
balanced at tolerance $\lambda$, use Lemma~\ref{cover}.
Otherwise take such a pin $p$ and split $B$ into $X=B\cap N_G(p)$
and $Y=B\setminus X$.

Starting with the single cell $Y$, choose a vertex of $X$ balanced
on each current cell at tolerance $\tau$, and split each cell into
its neighbors and nonneighbors. Repeat while possible, for at most
$K_0$ steps. Previously used vertices cannot be chosen again. If all
steps succeed, the $K_0$ cells corresponding to just one adjacency
each have size at least $\tau^{K_0}|Y|$ and give a positive comb.
Otherwise every vertex of $X$ has too few neighbors or too few
nonneighbors on some cell. For a common cell $Y'$ and common choice
of relation this holds for a set $X'$ of at least $|X|/2^{K_0+1}$
vertices. Apply Lemma~\ref{peel} between $X'$ and $Y'$ in the
corresponding graph with $q_0=\tau$ and $\xi=z$. We obtain the
second outcome or a comb with handles in $X'$ and teeth in $Y'$.
Every comb here has the second attachment described above.
Since $|Y'|\ge\tau^{K_0}|Y|$ and $\min\{|X|,|Y|\}\ge\lambda|B|$,
the fixed factors are absorbed in $c,b_1$, also taking
$4^{b_1}\ge K_0$.
\end{proof}

\subsection{Proof of Proposition~\ref{nested}}
\begin{proof}
We induct downwards on $d$, proving the two signs together.
All implicit constants in this proof may depend on $k,d,D$ and
the fixed exponents of the two input theorems. They are independent
of $K,W,z$ and of the order of $G$.

\paragraph{The last depth, negative sign.}
Suppose $d=k-1$. Trim the teeth to a common integer size at least
$W$. Use Lemma~\ref{lem:global-cells} with $T=K$ and
$m=\lceil K^P\rceil$, where $Pu>25$ and $Pv/2>D$ for the constants
of~\eqref{eq:global-packing-property}. A restricted set from that
lemma has the required parameters with $l=K$. Otherwise we obtain
$K$ parts of common size at least $W/(8m^2)$ with error at most
$8K^2m^{-u}\le(64K)^{-16}$ for large $K$. By
Corollary~\ref{simultaneous} we can retain at least half of each
part with error at most $z$, or obtain a pure blockade of length
$K\le l\le z^{-2}$ and width at least $W/(8m^2l^{13})$.
These bounds give $a=1$.

\paragraph{The positive sign at any depth.}
Apply Lemma~\ref{rainbow} and then Corollary~\ref{simultaneous}.
For constants $\alpha,\beta>0$ independent of $D$ the first step
gives $K^\alpha\le t\le K$ parts of size at least $W/K^\beta$.
If half of each part suffices, take $l=t$. If $d=k-1$, the other
outcome is a pure blockade of length $j\ge t$ and width at least
$W/(K^\beta j^{13})$. Otherwise this outcome is a deeper comb of
either sign with these dimensions, where $j\le z^{-2}$. Apply the
induction hypothesis at depth $d+1$ with the same $D,z$.
For common deeper exponents $a_*,b_*$ the output satisfies
\[
 K^{\alpha a_*}\le j^{a_*}\le l\le (j/z)^{b_*},\qquad
 \text{width or size}\ \ge W/(K^\beta j^{13}l^{b_*}).
\]
Both $K$ and $j$ are bounded by fixed powers of $l$. This proves
the claim for the positive sign, with lower exponent independent of $D$.

\paragraph{The negative sign at a smaller depth.}
Suppose $d<k-1$. Fix a common lower exponent $a_*>0$ from depth
$d+1$, decreasing it to at most one. Choose integers
\[
 E>12/a_*+10,\qquad D_*>\max\{D,30E+100\}.
\]
Use the deeper result at precision $D_*$ with a common upper exponent
$b_*$. Choose $K_0$ large enough for both deeper results and so that
every $s\ge K_0^{a_*}$ satisfies the estimates below. This choice
precedes the choice of $K_1$ at the present depth.

We first claim that for some $b\ge1$, every nonempty $B$ in a
single original tooth and every $0<z\le1/4$ have one of the
following outcomes, using all other original teeth as the fixed set
of pins.
\begin{enumerate}
\item[(i)] A subset of size at least $|B|/K^b$ uniform at $z$.
\item[(ii)] A blockade in $B$ of length $2\le l\le(K/z)^b$,
width at least $|B|/l^b$ and error at most $z$.
\item[(iii)] An $l^{-D}$-restricted subset of $B$ of size at least
$|B|/l^b$ for $K\le l\le(K/z)^b$.
\end{enumerate}

Apply Lemma~\ref{generic}. Its first two outcomes suffice directly,
using $l=2$ for the pair. In its third outcome apply the deeper result
to the comb of length $j\ge K_0$. Its parameter $s$ satisfies
$j^{a_*}\le s\le(j/z)^{b_*}$, and its size or width is at least
$|B|/(j^{b_1}s^{b_*})$. A blockade gives (ii), since $j\le s^{1/a_*}$.
A restricted set gives (iii) if $s\ge K$. It remains to deal with an
$s^{-D_*}$-restricted set $R$ with $s<K$.

\paragraph{Refining a restricted set.}
Start with the single block $R$. While there are fewer than $s$ blocks,
process a largest block $U$. We maintain
$\sum_A\sqrt{|A|}\ge\sqrt{|R|}$, so $|U|\ge|R|/s^2$.
Set
\[
 \lambda=s^{-E},\qquad q_0=2s^{-D_*+2},\qquad
 \xi=z/(100s^{2E+4}).
\]
If a pin $p$ is balanced on $U$ at tolerance $\lambda$, let
$X=U\cap N_G(p)$ and $Y=U\setminus X$. In the graph witnessing the
restriction of $R$, their density is at most
\[
 \frac{s^{-D_*}|R|}{\max\{|X|,|Y|\}}\le q_0 .
\]
Apply Lemma~\ref{peel} with rows $X$ and columns $Y$. Its first
outcome gives parts retaining at least a $1-\lambda$ fraction on
both sides since $2q_0^{1/8}\le\lambda$. Replace $U$ by these parts.
To check the invariant, let $t=\min\{|X|,|Y|\}/|U|$.
As $\lambda\le t\le1/2$,
\[
 \sqrt t+\sqrt{1-t}\ge 1+\sqrt t-t
       \ge 1+(1-1/\sqrt2)\sqrt\lambda .
\]
Multiplying by $\sqrt{1-\lambda}$ leaves at least one for
sufficiently large $s$. Each new block has size at least
$|R|/(2s^{E+2})$. If we reach $s$ blocks, the total number of
errors across them is at most $\xi|R|^2/2$. Indeed, charge each
pair to the split first separating its vertices and retain that
split's choice of edge or nonedge for their descendants. Thus
the error density on each final pair is at most
$2\xi s^{2E+4}\le z$, giving (ii) with $l=s$.

The second outcome of Lemma~\ref{peel} instead gives a deeper
comb with the path starting at $p,e,r$ and length of the comb
$j'\ge q_0^{-1/4}/2\ge s^{3/a_*}$. Its width is at least
$|R|/(s^{E+2}(j')^{13})$.
If there is no balanced pin, use Lemma~\ref{cover} at $\lambda,z$.
It gives a uniform subset of size at least $|R|/(2s^2)$, or a
deeper comb with path starting at $e,r$, length
$j'\ge s^{E/2}/2\ge s^{3/a_*}$ and width at least
$|R|/(4s^2(j')^2)$. A singleton can always be taken as uniform.

\paragraph{Accumulated losses.}
In either new comb, $j'\le4/\xi$. Apply the result at depth $d+1$
with $D_*,z$ as before. Its parameter $s'$ satisfies
\[
     s^2\le (j')^{a_*}\le s'\le (j'/z)^{b_*}.
\]
Its width or size is at least the new width divided by $(s')^{b_*}$.
Since $j'\le(s')^{1/a_*}$, the loss from $R$ is a factor at most
$(ss')^C$ for a fixed $C$. Stop at a blockade or at a restricted
set with $s'\ge K$. Otherwise repeat the refinement with $s'$ in
place of $s$. Each input scale is less than $K$, so all output
parameters are bounded by a fixed power of $K/z$.

For clarity, let $s_1,\ldots,s_m$ be the successive parameters.
The first loss is at most $s_1^C$, increasing $C$ if necessary.
Since $s_{i+1}\ge s_i^2$ we have
$\sum_{i<m}\log s_i\le\log s_m$. Hence
\[
            s_1^C\prod_{i=1}^{m-1}(s_i s_{i+1})^C
                \le s_m^{3C}.
\]
There are only finitely many repetitions. The last refinement
within $R$ costs at most another factor $2s_m^{E+2}$ if it yields
a blockade or a uniform set. A uniform exit occurs with $s_m<K$.
Thus all three bounds in the claim follow with a common $b$.

\paragraph{Combining the teeth.}
Choose an integer common tooth size $w\ge W$ by trimming, and
use the claim with $z'=zK^{-4b-4}$ in place of $z$. Start a
separate partition process in each tooth, with the tooth as the
only block. As long as there are fewer than $K$ blocks, process a
largest block $B$. We maintain $\sum_A|A|^{1/b}\ge w^{1/b}$, so
$|B|\ge w/K^b$. An outcome (iii), or an outcome (ii) with $l\ge K$,
finishes the proof with width or size at least $w/l^{2b}$.
For (ii) with $l<K$, replace $B$ by its $l$ children. This preserves
the sum bound and every child has size at least $w/K^{2b}$.
If the number of blocks reaches or exceeds $K$, keep $K$.
Charging errors to first separating splits as before gives error
at most $z'w^2/(2(w/K^{2b})^2)\le z$ on each pair.

An outcome (i) instead supplies a set $E_i$ in the current tooth
of size at least $w/K^{2b}$, uniform at $z'$ against all the other
teeth. If this happens in every tooth, each row and column of the
matrix between $E_i,E_j$ differs from a constant on at most a $z'$
fraction of its entries. Let $u,v$ be the respective fractions of
row and column constants equal to one. The disagreement between
these constants satisfies
\[
       \min\{u,1-u\}\le u(1-v)+(1-u)v\le2z'.
\]
Hence at most $3z'$ of the entries disagree with the majority row
constant. This gives $K$ blocks of error at most $z$.
All lengths are at most a fixed power of $K/z$, since
$1/z'=K^{4b+4}/z$. Enlarging the final upper exponent gives
Proposition~\ref{nested} with $a=1$ for this sign.
\end{proof}

\section{From combs to the Erd\H{o}s--Hajnal property}\label{sec:global}

\subsection{Making the dense pairs complete}
For a graph $J$, a \emph{rooted $(T,w)$-comb in $J$} means
a negative comb of length $T$, width at least $w$ and depth at
least zero in $G=\overline J$, as in Figure~\ref{fig:comb}.
In particular in $J$ the root is complete to all the teeth and
anticomplete to all the handles.

\begin{proposition}\label{clean}
Under the assumptions of Section~\ref{sec:comb} there exist
$B\ge1$ and $T_0\ge4$ such that the following holds for every
$0<x\le1/4$. Suppose $J=\overline G$ has a rooted $(T,w)$-comb
with $T_0\le T\le x^{-2}$ and $w\ge4$. For some integer
$T\le t\le x^{-2}$, either $J$ has a $(t,w/t^B)$-blockade
semisparse at $x$, or $J$ has a $t^{-5}$-restricted set of size at
least $w/t^B$.
\end{proposition}
\begin{proof}
Apply Proposition~\ref{nested} with $d=0$, the negative sign,
$D=5$, $K=T$ and $z=x^M$, where $M$ is a sufficiently large
constant chosen below. Put $t=\min\{l,\lfloor x^{-2}\rfloor\}$.
Then $T\le t\le x^{-2}$. If $l>t$, the bound $l\le(T/x^M)^b$
and $x^{-2}<t+1$ give $l\le t^{O(1)}$. Thus the restricted outcome
suffices. Otherwise take $t$ blocks from the blockade and independently
sample each down to their minimum size $U$. Use the signs chosen
before sampling. The expected total error over all pairs is at most
$t^2x^M$, so some choice has error at most $\eta=t^2x^M$ on every
pair. We have $U\ge w/t^{O(1)}$.

Write $\gamma=t^{-5}$ and $f=|F|$, with $F=N_{k-1}$ as before.
Use Theorem~\ref{viral} for $F$ with exponent $b_0$ and let
$c=b_0+f+1$. Choose $M$ so large that
\[
             ft\sqrt{\eta}\le\gamma^c/2,\qquad
             4\eta\gamma^{-2c}\le x.
\]
For example $M=20c+20$ works for sufficiently large $T_0$,
since $t\le x^{-2}$ and $x\le T_0^{-1/2}$.

In each block delete vertices having more than $\sqrt\eta U$
neighbors in any block paired with it at density at most $\eta$
in $G$. At most $t\sqrt\eta U$ vertices are lost per block.
Apply Theorem~\ref{viral} at $\gamma$ in each remaining block.
A restricted set of size at least $\gamma^{b_0}U/2$ suffices.
Otherwise each block contains at least
$\gamma^{b_0}(U/2)^f\ge\gamma^c U^f$ labeled copies of $F$.
Fix the images of all vertices except $v_*$ in each block so
that at least $\gamma^c U$ choices for $v_*$ remain. This is
possible by averaging over at most $U^{f-1}$ choices.

From each set of possible images delete every neighbor of the
fixed vertices in its sparse $G$-partners. The loss is at most
$ft\sqrt\eta U$, by the first deletion. If an edge still joined two
such sets in a sparse $G$-pair, one endpoint would complete a copy
of $F$ in its own block and the other would be adjacent to just
that endpoint on the copy. This is an induced $N_k$. Thus the
sparse $G$-pairs have become complete in $J$. The remaining pairs
have density at most $4\eta\gamma^{-2c}\le x$ in $J$ since each
retained part has size at least $\gamma^c U/2$. This gives the
claim after increasing $B$.
\end{proof}

\subsection{A general rooted-comb criterion}

We give the quantitative step needed to use the preceding alternative
in the sparsification framework of Huang, Ju and Zhou \cite{hjz}.
For disjoint sets $X,Y$, say that $Y$ is \emph{$x$-sparse to $X$}
if each vertex of $Y$ has at most $x|X|$ neighbors in $X$.
Two sets are \emph{mutually $x$-sparse} if this holds in both directions.

\begin{lemma}[Layout refinement]\label{lem:global-layout}
Let $d\ge1$, $0<\varepsilon<1/2$, $x=\varepsilon^{5d}$ and
$n=|J|\ge\varepsilon^{-10d^2}$. Suppose every induced subgraph $F$
of $J$ of size at least $\varepsilon^d n$ contains a $(k,|F|/k^d)$-blockade semisparse at
$x$ for an integer $2\le k\le x^{-1}$.
Then $J$ has an $(\varepsilon^{-1},\varepsilon^{10d^2}n)$-blockade
semisparse at $\varepsilon^d$.
\end{lemma}
\begin{proof}
We adapt the layout construction of \cite[Theorem 6.1]{nss}.
Take disjoint blocks $A_i$ and a graph on their indices with
every index edge representing a complete pair. Among all unordered
pairs of distinct vertices of $J$, call a pair decided unless both
lie in the same block. Thus pairs meeting vertices outside the blocks
are decided. A decided pair is wrong if it is an edge across two
blocks whose indices are nonadjacent. Maximize the number of blocks
subject to
\[
 |A_i|\ge\varepsilon^{2d}n,\qquad
 \sum_i |A_i|^{1/d}\ge n^{1/d},\qquad
 \#\{\text{wrong pairs}\}\le x\,\#\{\text{decided pairs}\}.
\]
The single block $V(J)$ is feasible. If there are at least
$\varepsilon^{-1}$ blocks, every nonedge pair of indices has density
at most $xn^2/(\varepsilon^{2d}n)^2=\varepsilon^d$. Otherwise a
largest block $A$ has size at least $\varepsilon^d n$ by the sum
condition. Take exactly $k$ blocks $B_i$ in $A$ from the hypothesis.
If $k\ge\varepsilon^{-1}$, they already have width
$\varepsilon^d x^d n\ge\varepsilon^{10d^2}n$ and qualify.
If $k<\varepsilon^{-1}$, replace $A$ by these $B_i$, retaining its
old index adjacencies and joining two of its new indices precisely
for a complete pair. Each new block has size at least
$\varepsilon^d|A|$ and the sum of their $1/d$ powers is at least
$|A|^{1/d}$. All previously decided pairs stay decided, and no such
pair becomes newly wrong. Among newly decided pairs only those across
incomplete pairs of $B_i$ can be wrong, and at most an $x$ fraction
of each such pair is wrong. This increases the number of blocks
while preserving every constraint, a contradiction.
\end{proof}

For a finite nonempty family $\mathcal H$, write
$\overline{\mathcal H}=\{\overline H:H\in\mathcal H\}$.
The family has the Erd\H{o}s--Hajnal property if there exists $e>0$ such that every
nonempty graph $G$ with no induced member of $\mathcal H$ satisfies $h(G)\ge |G|^e$.
It is \emph{leaf-reducible} if replacing some $H\in\mathcal H$ by
$H-v$ for a degree-one vertex $v$ gives a family with this property.
We recall also the \emph{wonderfulness} condition of \cite[Section 2.1]{hjz}.
There must be $a\ge6$ such that for each $0<y<1/2$ and each
$\overline{\mathcal H}$-free $J$ the following holds. Given
$l\ge y^{-a}$ disjoint sets of equal size $s$ that induce connected
graphs in $\overline J$, with each pair complete or mutually
$y^a$-sparse in $J$, either $J$ has a $y^4$-restricted subset of
size at least $s$, or some block $B_i$ has at most $y|J|$ vertices
$v$ outside the union satisfying $0<|N_J(v)\cap B_i|<s/2$.

\begin{theorem}[Rooted-comb criterion]\label{thm:criterion}
Let $\mathcal H$ be a finite nonempty leaf-reducible, wonderful
family. Suppose there are constants $B\ge1,T_0\ge4$ such that
whenever a $\overline{\mathcal H}$-free graph $J$ contains a rooted
$(T,w)$-comb with $w\ge4$, $0<x\le1/4$ and $T_0\le T\le x^{-2}$,
there is an integer $T\le t\le x^{-2}$ for which $J$ has either
a $(t,w/t^B)$-blockade semisparse at $x$ or a $t^{-5}$-restricted
induced subgraph of size at least $w/t^B$.
Then $\mathcal H$ has the Erd\H{o}s--Hajnal property.
\end{theorem}
\begin{proof}
We use three results in the formulation of Huang, Ju and Zhou,
who derive them from work of Nguyen, Scott and
Seymour~\cite[Lemma~5.1]{ordered}, \cite[Lemmas~5.2 and~5.3]{nss}.
We record the forms needed.
Their leaf lemma \cite[Lemma 2.7]{hjz} gives constants $d_0,h_0$
such that a $y$-sparse $\mathcal H$-free graph of order $n$ either
has a $y^4$-restricted subset of size at least $y^{4d_0+1}n$, or
has an anticomplete pair $X,Y$ with
$|X|\ge y^{4d_0+1}n$ and $|Y|\ge(1-h_0y)n$.
Their comb lemma \cite[Lemma 2.10]{hjz} says that for
$0<x\le y\le2^{-8}$, a $y^3$-sparse graph of order $n\ge y^{-4}$
is $2y^4$-sparse, or has disjoint $X,Y$ with
$|X|\ge y^4n$, $|Y|\ge(1-4y)n$ and $Y$ $x$-sparse to $X$, or
contains a rooted $(T,y^4n/T^2)$-comb with $y^{-1}\le T\le x^{-2}$.
Their partition lemma \cite[Lemma 2.8]{hjz} applies for $A>1$,
$b>0$, $c_0=2^{-4b}$, $0<y\le c_0$, $0<x<1/2$, and
$n\ge y^{-(A+2)}$. If every induced $F$ of size at least $c_0 n$
has disjoint $X,Y$ with
$|X|\ge y^A |F|$, $|Y|\ge(1-by)|F|$, and $Y$ complete or
$x$-sparse to $X$, then there is a $(y^{-1},y^{A+2}n)$-blockade
that is semisparse at $x$. The cited statement in fact gives
one-sided degree bounds for the sparse pairs.

Choose $b\ge\max(4,h_0)$ so large that $c_0\le T_0^{-1}$, and
$A\ge\max(9,4d_0+1,B+6)$, $C=A+2$. Let $0<x\le y\le c_0$.
First consider a $y^3$-restricted $\overline{\mathcal H}$-free
graph $F$ of order $f\ge x^{-A}$.
If $\overline F$ is $y^3$-sparse, apply the leaf lemma in $\overline F$.
If $F$ is $y^3$-sparse, apply the comb lemma in $F$.
In either case we have the pair required by the partition lemma,
a $2y^4$-restricted set of size at least $y^A f$, or a comb of
the specified dimensions. In the leaf case the anticomplete pair
in $\overline F$ is complete in $F$. For this comb $T\ge y^{-1}\ge T_0$,
$w=y^4f/T^2\ge f/T^6$ and $w\ge x^8 f\ge4$.
Since $w\ge f/T^6\ge f/t^6$, the hypothesis gives either
a $(t,f/t^A)$-blockade semisparse at $x$ or a $t^{-5}$-restricted
set of size at least $f/t^A$, with $y^{-1}\le t\le x^{-2}$.

Suppose now our graph has order $n\ge x^{-C}$ and is
$c_0y^3$-restricted. Every induced $F$ of order $f\ge c_0n$ is
$y^3$-restricted and $f\ge x^{-A}$. If all such $F$ give the pair,
the partition lemma applies. Keep $k=\lceil y^{-1}\rceil\le x^{-2}$
blocks of width $y^Cn\ge n/k^C$. Otherwise apply a different
outcome in one $F$. Since $c_0\ge y$ and all lengths are at least
$y^{-1}$, the resulting alternatives in the whole graph are
\begin{align*}
 &\text{a $2y^4$-restricted set of size at least $y^Cn$},\\
 &\text{a $(k,n/k^C)$-blockade semisparse at $x$,
                  \quad $y^{-1}\le k\le x^{-2}$},\\
 &\text{a $t^{-5}$-restricted set of size at least $n/t^C$,
                  \quad $y^{-1}\le t\le x^{-2}$}.
\end{align*}

Fix $S=3C+3$, $\xi=c_0^{10}$, and $0<x<c_0^3$. In a
$\xi$-restricted graph of order $n\ge x^{-C-4S}$, start with
$\lambda=\xi$ and the whole graph. Maintain a $\lambda$-restricted
subgraph of size at least $\lambda^S n$. While
$\lambda>x^{10/3}$ put $y=\lambda^{3/10}$. Then
$x< y\le c_0$ and $\lambda\le c_0y^3$ since
$\lambda^{1/10}\le c_0$. The current order exceeds $x^{-C}$.
Apply the preceding alternatives inside the current subgraph. A
blockade of length $k\ge y^{-1}$ has width at least
$n/k^{C+10S/3}$, since $\lambda^S=y^{10S/3}\ge k^{-10S/3}$.
For the first restricted alternative put $\lambda'=y^{11/3}$, which
is at least $2y^4$, and observe
$y^{C+10S/3}\ge y^{11S/3}=(\lambda')^S$.
For the last put $\lambda'=t^{-5}$. Its retained fraction of $n$
is at least $t^{-C-10S/3}\ge t^{-5S}$. Both updates preserve the
invariant and give $\lambda'\le\lambda^{11/10}$. Hence the process
terminates. Since $\xi>x^{10/3}$, the final update is of one of these
two forms. It gives $\lambda'\ge x^{11/3}$ in the first case and
$\lambda'\ge x^{10}$ in the last. We have obtained an $x$-restricted
set of size at least $x^{10S}n$, or a $(k,n/k^D)$-blockade semisparse at $x$ for $c_0^{-1}\le k\le x^{-2}$, where
$D=C+10S/3$.

R\"odl's theorem in the form we use says that for every finite graph $H$ and every
$0<\xi\le1/2$ there exists $\delta=\delta(H,\xi)>0$ such that every $H$-free graph of order
$n$ has a $\xi$-restricted induced subgraph of order at least $\delta n$ \cite{rodl}, see
also~\cite[Theorem~2.4]{nguyenpaths}. Apply it with the fixed $\xi=c_0^{10}$ to any one
member of $\overline{\mathcal H}$. Every $\overline{\mathcal H}$-free graph therefore has
the required initial set of order at least $\delta n$. Choose an integer $d\ge8$ larger
than
$C+4S+2$ and $4D+\log_2(1/\delta)+2$, with
$2^{-d}<\min(\delta,c_0^3)$. For $0<x<2^{-d}$ and $n\ge x^{-d}$
the initial set has size at least $x^{-C-4S}$. We obtain an
$x$-restricted subset of size at least $x^{10S+1}n$, or a $(k,\delta n/k^D)$-blockade
semisparse at $x$. In the latter case keep
$q=\lfloor\sqrt k\rfloor$ blocks. Then $2\le q\le x^{-1}$ and
$k<(q+1)^2\le q^4$, so $\delta n/k^D\ge n/q^d$.

We state the implication from \cite[Lemma~1.12 and Section~3]{hjz} in the form used here.
Let a finite family be leaf-reducible and wonderful. Suppose there are constants $a_1\ge3$,
$a_2\ge8$, $a_7\ge4$, $a_8>0$ such that for every $0<\varepsilon<1/2$, every
$\overline{\mathcal H}$-free graph of order $n\ge1$ has at least one of the following
properties.
\begin{enumerate}
\item an $(\varepsilon^{-1},\varepsilon^{a_1}n)$-blockade semisparse at $\varepsilon^{a_2}$.
\item a clique or an independent set of size at least $\varepsilon n$.
\item an $\varepsilon^{a_7}$-restricted set of size at least $\varepsilon^{a_8}n$.
\end{enumerate}
Then $\mathcal H$ has the Erd\H{o}s--Hajnal property. These three alternatives imply the
condition called \emph{generalized niceness} in that lemma, with its parameters
$c_3=c_4=c_5=c_6=1$.

To verify this implication's hypotheses, set $x=\varepsilon^{5d}$. If $n<\varepsilon^{-1}$,
a singleton gives the second alternative. If $\varepsilon^{-1}\le
n\le\varepsilon^{-10d^2}$, take $\lceil\varepsilon^{-1}\rceil$ singleton blocks. For larger
$n$, every induced $F$ with $|F|\ge\varepsilon^dn$ has $|F|\ge x^{-d}$. Either one such $F$
gives an $\varepsilon^{5d}$-restricted set of size at least $\varepsilon^{d+5d(10S+1)}n$,
or all such $F$ give the blockades required by Lemma~\ref{lem:global-layout}. Thus the
hypotheses hold with
\[
 (a_1,a_2,a_7,a_8)=(10d^2,d,5d,d+5d(10S+1)).
\]
This proves the criterion.
\end{proof}

\subsection{A vertex mixed on many connected blocks}
We return to $H=N_k$, $F=N_{k-1}$. This last step verifies the
connected-block hypothesis of the criterion. We use the substitution
theorem of Alon, Pach and Solymosi~\cite[Theorems~1.1 and~2.1]{aps}.
Substituting a graph $B$ for
a vertex of $A$ means replacing the vertex by a copy of $B$ with
the same outside neighbors. If $A,B$ have the Erd\H{o}s--Hajnal
property, the resulting graph does too. Write $A[B]$ for substitution
at every vertex, and $\sqcup$ for disjoint union with no edges
between the summands.

\begin{lemma}\label{wonderful}
If $F$ has the Erd\H{o}s--Hajnal property, then $\{H\}$ is wonderful.
\end{lemma}
\begin{proof}
Define $J_1=J_2=K_1$ and $J_{i+1}=F[J_i]$ for $i\ge2$. Put
$Q=J_k\sqcup P_4$. This graph has the Erd\H{o}s--Hajnal property
by substitution, since $P_4$ is an induced subgraph of $F$ and
disjoint union uses substitution in $\overline{K_2}$. Let $\rho>0$
be an exponent for $Q$. Choose $a\ge7$ with
\[
           (a-1)\rho\ge5,\qquad
           2^{-a}<\min\{1/6,1/|J_{k+1}|\}.
\]

Let $J$ be $\overline H$-free and $G=\overline J$. Take $l\ge y^{-a}$
blocks of equal size $s$ as in the definition of wonderfulness, and put
$\eta=y^a$. They are connected in $G$. In $G$ each pair is
anticomplete or each vertex is nonadjacent to at most $\eta s$
vertices in the other block. Join their indices in a graph $L$ in
the latter case. For a vertex $v$ outside the blocks, let $I(v)$
consist of the indices of blocks in which $v$ has more than $s/2$
neighbors and at least one nonneighbor in $G$.

We claim that $L[I(v)]$ is $Q$-free. Suppose it contains $Q$.
In the blocks of the $J_k$ part we can find an induced path of
length $k$ starting at $v$, with every vertex after $v$ in these
blocks. For $k=1$ choose a neighbor in the single block.
For $k\ge2$ we use Nguyen's rooted path lemma~\cite[Lemma~4.8]{nguyenpaths},
a version of the path argument of Gy\'arf\'as~\cite{gyarfas}.
Its specialization here is as follows. Suppose a forbidden graph
has an induced path $g_0,\ldots,g_k$ such that deleting $g_0,\ldots,g_{k-1}$
leaves a connected graph of order at least two, and the vertices
off the path have no neighbors among $g_0,\ldots,g_{k-1}$.
Use the graph obtained by deleting $g_0$ in the recurrence for
$J_i$. In a graph excluding the forbidden graph, take disjoint
connected blocks indexed by $J_k$, with anticomplete pairs at
nonedges and less than a $1/|J_{k+1}|$ fraction of nonneighbors at
each vertex of an edge pair. If an outside vertex is mixed on every
block, the asserted path exists. Here $g_0$ is the tip of the
length-$k$ arm, $g_k$ is its corner and the remaining connected
graph is the bull. The one-vertex deletion is $F$ and the assumed
block conditions hold by the choice of $a$.

Write $P,A,B,R$ for the four other blocks in path order.
Choose nonneighbors $p\in P$ and $q\in R$ of $v$. Choose a neighbor
$u\in A$ of $v$ adjacent to $p$, then a neighbor $w\in B$ of $v$
adjacent to $u,q$. There are more than $(1/2-\eta)s$ and
$(1/2-2\eta)s$ choices, respectively. The triangle $v,u,w$ has
arms $u,p$ and $w,q$, with $pw,qu,pq$ absent by the nonedges
of the index path. The $J_k$ blocks are anticomplete to all four
blocks, so the induced path from $v$ supplies the third arm with
no extra edge. This contradicts $H$-freeness.

If some $|I(v)|\ge yl$, the graph on these indices has a homogeneous
set of size $p\ge(yl)^\rho\ge y^{-5}$. Its blocks have a union of
size $ps$ in which $G$ or $J$ has maximum degree at most
$(1/p+\eta)ps\le y^4ps$. Otherwise summing $|I(v)|$ over the
outside vertices gives a block counted at most $y|J|$ times.
The definition of $I(v)$ in $G$ is precisely the condition
$0<|N_J(v)\cap B_i|<s/2$ in $J$. This proves the lemma.
\end{proof}

\subsection{Completion of the induction}
\begin{proof}[Proof of Theorems~\ref{main} and~\ref{local}]
For $k=1$ the graph $F=N_0$ is the bull, which has the
Erd\H{o}s--Hajnal property by Chudnovsky and Safra~\cite{bull}.
Theorem~\ref{thm:trace} gives the local bound for $k=1$ without
any assumption about the net. Thus Proposition~\ref{clean} applies.
The family $\{N_1\}$ is leaf-reducible by deletion of the chosen
leaf and wonderful by Lemma~\ref{wonderful}. Theorem~\ref{thm:criterion}
proves Theorem~\ref{main} for $k=1$.

Now Theorem~\ref{trace} and Lemma~\ref{long} prove the local bound
simultaneously for all $k\ge2$. Taking the maximum of the two local
exponents proves Theorem~\ref{local}. Given $k\ge2$ and the result
for $N_{k-1}$, deleting the tip gives leaf-reducibility and
Lemma~\ref{wonderful} gives wonderfulness. Proposition~\ref{clean}
and Theorem~\ref{thm:criterion} then give the result for $N_k$.
All constants in this step depend only on $k$ and fixed exponents
from earlier steps. In particular $c_k$ is independent of the order
of the host.
\end{proof}

\paragraph{AI assistance.}
The author posed the problem and directed the investigation.
OpenAI's Codex was used extensively to develop the arguments,
check the case analysis and draft the manuscript. The argument in
Lemma~\ref{finite} gives explicit witnesses and requires no
computer calculation.

\end{document}